\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm,booktabs}
\usepackage{microtype,needspace}
\numberwithin{equation}{section}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\St}{\operatorname{St}}
\newcommand{\Rist}{\operatorname{Rist}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Fix}{\operatorname{Fix}}

\newcommand{\llog}{\mathcal L}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\supp}{\operatorname{supp}}
\hypersetup{pdftitle={Free pro-p subgroups of branch groups and uniform Hausdorff spectra},pdfauthor={Zirun Nie}}
\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}
\begin{document}
\begin{center}
{\fontsize{19bp}{23bp}\selectfont\bfseries Free pro-\textit{p} subgroups of branch groups\\ and uniform Hausdorff spectra\par}
\vspace{6pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 4.0, 23 December 2026
\end{center}

\noindent\textbf{Abstract.}
Let $G$ be a closed pro-$p$ group of automorphisms of a locally finite rooted tree. Suppose that every vertex has a nontrivial rigid stabilizer. We prove that each rigid stabilizer and each nontrivial closed subnormal subgroup contains a closed free pro-$p$ subgroup of every finite or countably infinite rank. This proves the assertion for just infinite branch pro-$p$ groups attributed to Wilson by Abért and Virág. The proof recovers counts of scattered subwords modulo $p$ from finite tree actions. When $G$ is finitely generated and regular branch, we construct a free pair of any prescribed strong dimension $\alpha\in[0,1]$. In the group it generates a single normal generator realizes any $\beta\in[0,\alpha]$.In a finite continuous quotient of derived length $L$, both proportions of logarithmic order persist after $z$ derived steps with error $O(e^{-\delta(L-z)})$ for $0\le z\le L$. We also prove a common periodicity law for the derived series of open normal subgroups and a uniform formula for the derived lengths of their finite images.

\section{Free subgroups and finite quotients}

An abstract free pair in a compact group can satisfy a relation given by a limit of words. One way to see the difficulty is to try to map the pair to two chosen elements of a finite $p$-group. An abstract homomorphism exists. Continuity asks for one finite observation of the pair that detects \emph{every} failure of a word to become the identity in the target. We first construct these observations inside a single subtree, with no assumptions on the rates of branching.

Throughout, $p$ is prime. For a vertex $u$ write $T_u$ for the subtree of its descendants, including $u$. The rigid stabilizer $\Rist_G(u)$ consists of the elements fixing every vertex outside $T_u$. We give the automorphism group of a rooted tree the topology of agreement on finite levels. Subgroups generated in a profinite group will be closed unless specified otherwise, and $H'$ denotes the closed derived subgroup. Write $U^{(0)}=U$, $U^{(z+1)}=(U^{(z)})'$ and $\operatorname{dl}(P)=\min\{z:P^{(z)}=1\}$ for a finite soluble group $P$.

\Needspace{5\baselineskip}
\begin{theorem}\label{th:weak}
Let $G$ be a closed pro-$p$ subgroup of the automorphism group of a locally finite rooted tree. Suppose $\Rist_G(u)\ne 1$ at every vertex. Every $\Rist_G(u)$ contains a closed free pro-$p$ subgroup of any prescribed finite or countably infinite rank. Every nontrivial closed subnormal subgroup of $G$ also contains such a subgroup.
\end{theorem}

For a countably infinite basis the generators converge to $1$, and the universal property is for assignments converging to $1$. Subnormality means a finite chain of normal inclusions. The hypotheses allow several orbits on a level.

Abért and Virág \cite[p.~3, immediately before Conjecture~8]{av} attribute to Wilson the conjecture that every just infinite branch pro-$p$ group contains a nonabelian free pro-$p$ subgroup. This follows by applying Theorem~\ref{th:weak} to the branch action. A just infinite profinite group is infinite and every nontrivial closed normal subgroup has finite index. Thus even an infinite continuous branch image of such a group is faithful. In the presence of torsion in every open subgroup, Grigorchuk, Herfort and Zalesskii proved the stronger universality assertion for branch pro-$p$ groups \cite[Theorem~2]{ghz}, see also \cite[Theorem~3.12]{luo}. Our use of an element of order $p$ takes place entirely in a finite permutation image.

Abért and Virág's own Conjecture~8 concerns \emph{all} positive-dimensional closed subgroups of the iterated wreath product of $C_p$. Our hypothesis is different. Positive dimension can occur in a level-transitive action with trivial rigid stabilizers at some vertices \cite[Theorem~A]{fa}. Theorem~9 of \cite{av} handles level-transitive groups of dimension one. For the distinct questions of abstract freeness and freeness of the boundary action see Fariña-Asategui and Radi \cite[Theorems~1 and 1.1]{fr}.

\subsection{Prescribing dimension}

To ask how large a free pair can be, take the regular $d$-ary rooted tree, $d\ge2$. Its vertices are the finite words on $d$ letters. We use left actions and define the section $g|_v$ by $g(vw)=g(v)g|_v(w)$. Write $\iota_v(g)$ for the automorphism acting by $g$ under $v$ and trivially elsewhere, and $U_v=\iota_v(U)$. Denote the levels by $L_n$, their pointwise stabilizers in $G$ by $\St(n)$ and the image of $U\le G$ on $L_n$ by $U_n$. The cylinder $[v]$ of rays through $v$ has uniform boundary measure $\mu([v])=d^{-|v|}$.

Our regular branch assumptions are that $G$ is closed, topologically finitely generated, level-transitive and self-similar, and has an open normal subgroup $K$ containing $\prod_{v\in L_1}K_v$. Thus all sections lie in $G$, each level is one orbit, and $K$ contains its copies at every vertex. Starting with a finite-index branching subgroup one may take its closure and then its normal core. Indeed the product of the child copies of the core is normal in $G$ by self-similarity and lies in the original closed branching subgroup. See \cite[Definition~2.2 and Lemma~4.2]{fgu}.

For an open normal subgroup $N$ of $G$ put
\[
 B(N)=\log[G:N],\qquad \llog_N(U)=\log[U:U\cap N].
\]
Logarithms with no base indicated are natural. A normal filtration is a descending sequence of such $N$ starting at $G$ with trivial intersection. In the metric with scale $[G:N]^{-1}$ at $N$, the Hausdorff dimension of a closed subgroup is the lower limit of $\llog_N(U)/B(N)$ along the filtration \cite[Theorem~2.4]{bs}. We say the dimension is strong if the ratio converges. Write $\langle\!\langle w\rangle\!\rangle_H$ for the closed normal closure of $w$ in $H$.

\Needspace{5\baselineskip}
\begin{theorem}\label{th:free}
Under the regular branch assumptions, suppose $G$ is pro-$p$. There are $C,\delta>0$ depending only on the action and $K$ with the following property. Given $\alpha\in[0,1]$ and an integer $r\ge2$, one can choose a closed free pro-$p$ subgroup $H\le K$ of rank $r$. For every $\beta\in[0,\alpha]$ there is a $w\in H'$ such that $W=\langle\!\langle w\rangle\!\rangle_H$ satisfies, with the same $H$,
\begin{align}
 \big|\llog_N(H^{(z)})-\alpha B\big| &\le C B e^{-\delta(L-z)},\label{eq:free}\\
 \big|\llog_N(W^{(z)})-\beta B\big| &\le C B e^{-\delta(L-z)}\label{eq:normal}
\end{align}
for every open normal $N$ of $G$ and every integer $0\le z\le L$, where $B=B(N)$ and $L=\operatorname{dl}(G/N)$. At $\alpha=0$ we also have $\llog_N(H)\le C(1+\log(1+B))^2$.

For $\alpha>0$ we can choose $H$ so that every nontrivial closed subnormal subgroup $V$ of $H$ has positive strong dimension in $G$ for every normal filtration. If $V$ is subnormal through $q$ normal inclusions and moves a vertex at level $m$, then
\[
 0\le L-\operatorname{dl}(VN/N)\le q+C(m+1)
\]
uniformly in $N,V$ and the original choices of $\alpha,r$.
\end{theorem}

In particular the same free pair works for every normal filtration, including the Frattini and power filtrations of the closure of the first Grigorchuk group. For a filtration induced on $H$ by intersection, the denominator becomes $\llog_N(H)$. Thus when $\alpha>0$ the normal subgroups in \eqref{eq:normal} have every strong dimension in $[0,1]$ relative to $H$, simultaneously for all these induced filtrations. For full normal spectra in other two-generated groups and for specific series, see \cite{dk,dt}.

The estimates allow the number of derived steps to depend on the quotient. For example, after $\lfloor 9L/10\rfloor$ steps, the image of $H$ still accounts for a fraction $\alpha+O(e^{-\delta L/10})$ of the logarithmic order of $G/N$. More generally the error in the fraction tends to zero as soon as $L-z\to\infty$. At step $L$ the image is trivial.

\subsection{Derived lengths of finite images}

For an open normal subgroup $U$ put
\[
 \kappa(U)=\max\{k:U\le\St(k)\},\qquad X(U)=\log_d(1+B(U)).
\]
A profinite group is prosoluble if all its finite continuous images are soluble. We now allow arbitrary profinite $G$ under the regular branch assumptions.

\Needspace{6\baselineskip}
\begin{theorem}\label{th:period}
There are integers $i\ge0$ and $a,b\ge1$ common to all open normal subgroups $U$ of $G$. Each $U^{(z)}$ is open and normal in $G$. If $U$ is prosoluble, then
\begin{align}
 \kappa(U^{(z+a)})&=\kappa(U^{(z)})+b &&(z\ge i),\label{eq:stride}\\
 \operatorname{dl}(U_{n+b})&=\operatorname{dl}(U_n)+a &&(n>\kappa(U^{(i)})).\label{eq:stride-inv}
\end{align}
For every such $U$ and every open normal subgroup $N$ of $G$,
\begin{equation}\label{eq:window}
 \operatorname{dl}(UN/N)=\frac ab\max\{0,X(N)-X(U)\}+O(1),
\end{equation}
with error bounded independently of $U,N$. For the remaining $U$, the depth $\kappa(U^{(z)})$ is constant for $z\ge i$, and the series eventually stabilizes at an open perfect subgroup.
\end{theorem}

The two kernels in \eqref{eq:window} need not be comparable. For $G$ pro-$p$ and $U=G$, this gives $L=(a/b)\log_d(1+B)+O(1)$. Hence for each fixed $0<\varepsilon<1$ both errors in Theorem~\ref{th:free} are $O_\varepsilon(B^{1-\eta})$ for some $0<\eta<1$, uniformly up to $z\le(1-\varepsilon)L$. A positive target $\theta$ (either $\alpha$ or $\beta$) also forces the corresponding image to have derived length at least
\[
 L-O\big(1+\log(1/\theta)\big).
\]
Indeed substitute the derived length of that image for $z$ in its estimate.

For individual branch groups much more detailed descriptions are available. See Bartholdi, Grigorchuk and Šunić \cite[Theorem~7.1]{bgs} for the first Grigorchuk group, and Petschick \cite[Theorem~1.1]{pet} for indices of derived subgroups of GGS-groups with nonconstant defining tuple on a tree of odd prime degree. Our proof uses the finite set of possible section images at the last fixed level. This gives a common recurrence without a presentation of the group or of the derived subgroups.

\subsection{Finite tests and independent actions on subtrees}

We prove Theorem~\ref{th:weak} first. A short word such as $iji$ illustrates the point of the construction. A change to the action of $i$ records the two suffixes $ji$ and the empty word. Successive changes let us count occurrences of any prescribed subsequence, with gaps allowed. The counts needed for a finite target are finite in number.

We then separate the question of finite quotients from the choice of generators. A subgroup supported on the left half of a binary tree might be expected to account for half the logarithmic order. In an arbitrary quotient the two halves may have overlapping images, even arbitrarily late in a filtration. Sections~\ref{sec:depth}--\ref{sec:saturation} bound this overlap and transfer a level estimate to all finite quotients. An estimate along subnormal chains with a growing number of inclusions is given in Theorem~\ref{th:chain}.

Finally we arrange the two generators. On each of a family of long cycles one generator advances by one place. The other acts separately at the places of the cycle. Used separately, even whole families of the two kinds of generators have dimension zero. Used together, they recover independent actions on almost all of the chosen cylinders. For freeness we have to change their actions without spoiling the recovery. The key estimate in Section~\ref{sec:testing} is that a test of degree $k$ needs changes at only $k$ places, altogether over all letters and independently of the length of the cycle. Theorem~\ref{th:joint} describes the resulting families. Section~\ref{sec:separate} uses the recovered actions to estimate the derived subgroups even when $z$ is close to $L$.

For comparison, \cite[Theorem~1.1]{two} gives two generators for the level spectrum of weakly regular branch groups. In the finitely generated regular branch case its finite-level quotient estimate and Lemma~\ref{lem:sandwich} below already give two generators for all normal filtrations. The normal-spectrum construction there uses commuting choices on disjoint cylinders. A free pro-$p$ pair requires a different arrangement. Here an earlier choice can affect a later cylinder, and we will control that effect in the construction of $w$.

\section{Recovery of a free basis from a subtree}\label{sec:weak}

Let $I$ be a set of letters and $I^*$ the monoid of positive words, including the empty word $1$. For a marking $a=(a_i)_{i\in I}$ in a group, let $a(w)$ denote evaluation in the written order. For a function $f:I^*\to\Fp$ put
\[
 (S_i f)(w)=\sum_{w=uiv} f(v).
\]
Define $c_1=1$ and $c_{it}=S_i c_t$. Thus $c_t(w)$ counts the ways of choosing the letters of $t$ in order in $w$, modulo $p$. For example $c_{ij}(iji)=1$ and $c_{ii}(iii)=3$ in $\Fp$ when $i\ne j$.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:words}
For a marking $b$ of finite support in a finite $p$-group $Q$, there is a finite set $\mathcal D\subset I^*$ such that
\[
 \big(c_t(w)=c_t(w')\quad\text{for all }t\in\mathcal D\big)
 \ \Longrightarrow\ b(w)=b(w').
\]
\end{lemma}
\begin{proof}
Let $M$ be the span of all $c_t$ over $\Fp$. It contains the constants and is stable under each $S_i$. In the space of functions $Q\to\Fp$ let $U$ consist of the $f$ for which $w\mapsto f(qb(w))$ lies in $M$ for every $q\in Q$. The subspace $U$ is invariant under left translation.

If the quotient by $U$ is nonzero, it has a nonzero fixed point. Indeed its cardinality is divisible by $p$, every nonsingleton orbit has size divisible by $p$, and zero is fixed. Lift a nonzero fixed point to $f$. Every difference $f(qb_i z)-f(qz)$, as a function of $z$, lies in $U$. With $J$ the support of $b$, telescoping from the left gives
\[
 f(qb(w))=f(q)+\sum_{i\in J}S_i\big(v\mapsto f(qb_i b(v))-f(qb(v))\big)(w).
\]
The right side lies in $M$, contradicting $f\notin U$. Applying the result to the indicators of the elements of $Q$ gives finitely many linear combinations, whose combined list of words suffices.
\end{proof}

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:factor}
Let $a$ mark a profinite group and let $H$ be the closed subgroup it generates. Suppose a finite continuous image of $H$ has the following property. Whenever two positive words in $a$ agree in that image, the corresponding words in a finite group marking $b$ agree as well. Then $a_i\mapsto b_i$ extends uniquely to a continuous homomorphism on $H$.

Suppose instead that $H$ is pro-$p$ and the preceding test is available for every finite $p$-group marking of finite support. If $a_i\to1$ off finite subsets, the marking freely generates $H$ in the pro-$p$ category.
\end{lemma}
\begin{proof}
Every element of the finite image is a positive word, since an inverse there is a nonnegative power. The hypothesis makes evaluation at $b$ a well-defined homomorphism on that image. Uniqueness follows from density. For any marking $b_i\to1$ in a pro-$p$ group, the induced markings in its finite continuous quotients have finite support. Uniqueness makes the extensions compatible, so the inverse limit gives the desired continuous homomorphism.
\end{proof}

The same reasoning works for a continuous marking of a pointed compact space, with the basepoint sent to $1$. One uses all continuous pointed maps to finite $p$-groups as tests. We will use this form in Section~\ref{sec:testing}.

\subsection{A central cycle in a finite orbit}

For this section assume the hypotheses of Theorem~\ref{th:weak}. Fix a vertex $u$, put $H=\Rist_G(u)$, and let $x$ be a descendant of $u$. A reading in $T_u$ is a function of the form
\[
 w\longmapsto f(a(w)x),\qquad a_i\in H,\qquad f:Hx\longrightarrow\Fp.
\]
Only the finite orbit $Hx$ is observed.

\Needspace{5\baselineskip}
Consider the first two bits of a binary ray. Let $j$ toggle the first bit and let $i$ toggle the second bit when the first is $1$. Starting at $00$, the second bit after applying $w$ is $c_{ij}(w)$ modulo two. Every occurrence of $i$ sees the parity of the $j$'s to its right. In a general subtree we have no reason to expect that a lift of the first toggle leaves the second bit alone. We cancel its contribution by comparing two runs.

\begin{lemma}\label{lem:increment}
Applying $S_i$ to a reading gives the difference of two readings in the same subtree. They use the same new observation point and their markings differ only at the letter $i$. Both markings are trivial off the union of the original support and $\{i\}$.
\end{lemma}
\begin{proof}
Choose a descendant $y$ of $x$ moved by $\Rist_G(x)$. Let $P$ be the permutation group induced by $D=\{h\in H:hx=x\}$ on $Y=Dy$. The rigid subgroup at $x$ is normal in $D$, and its image is a nontrivial normal subgroup of the finite $p$-group $P$. By counting conjugacy classes this image meets the center nontrivially. Choose $z$ of order $p$ in the intersection and lift it to an element of $\Rist_G(x)$. A central permutation with a fixed point on a transitive set fixes every point. Hence the cycles of $z$ on $Y$ all have length $p$. Choose a function $\gamma:Y\to\Fp$ increasing by $1$ under $z$.

For each $s\in Hx$ choose $t_s\in H$ with $t_s x=s$, using $t_x=1$. The sets $t_sY$ are disjoint and have union $Hy$. In the coordinates $t_s v=(s,v)$ every $h\in H$ acts by
\[
 (s,v)\longmapsto (hs,h_s v),\qquad h_s=(t_{hs}^{-1}h t_s)\big|_Y\in P.
\]
In particular $h_s$ commutes with $z$. The product of the transported rigid lifts of $z^{f(s)}$ at the vertices $s$ belongs to $H$ and acts by $(s,v)\mapsto(s,z^{f(s)}v)$. Call this product $b$.

Replace $a_i$ by $a_i b$, keeping all other entries, to obtain $\widetilde a$. In evaluating $w=u_1 i v$ from the right, this change adds $f(a(v)x)$ to the exponent of $z$ at the indicated occurrence. Subsequent transport commutes with $z$. Thus, extending $\gamma$ to $Hy$ by the chosen coordinates, we have
\[
 \gamma(\widetilde a(w)y)-\gamma(a(w)y)
     =\sum_{w=u_1 i v} f(a(v)x).
\]
This is the required difference.
\end{proof}

\subsection{Combination of the subtree data}

\begin{proof}[Proof of Theorem~\ref{th:weak}]
The constant $1$ is a reading with the trivial marking. By Lemma~\ref{lem:increment}, $c_t$ is a sum of at most $2^{|t|}$ signed readings in any prescribed subtree, using only the letters of $t$. We must realize these readings with one marking.

Below any vertex there are arbitrarily large orbits of its rigid subgroup. In fact, starting with the singleton orbit of the vertex, pass to a descendant of a representative moved by the rigid subgroup there. Above each point of the old orbit the new orbit has at least two points, by transport. Repeat this argument. In particular, inside $T_u$ we can first choose $2^{|t|}$ distinct translates of one subtree, then produce the readings inside that subtree, and transport one to each translate. For each letter multiply its rigid elements on these disjoint supports. The resulting tuple reads $c_t$ by finitely many point observations.

There is an infinite antichain below $u$. At each step choose two incomparable descendants using a rigid displacement, keep one, and continue below the other. Allocate one member of the antichain to each word $t$ on the countable alphabet $I$. For each letter take the product of its elements in all the assigned subtrees. At every depth only finitely many factors can act, so the product converges and belongs to $\Rist_G(u)$. Each factor marking uses only finitely many letters. Hence the resulting basis converges to $1$ off finite subsets. Lemmas~\ref{lem:words} and~\ref{lem:factor} give the asserted freeness.

For the last assertion let $N$ be at the bottom of a finite subnormal chain, and take $g\in N$ moving $x$. Say that a group has local action below $x$ if, for every descendant $v$ of $x$, it contains a rigid element at $v$ moving a descendant. This property passes from a group $D$ in the chain to the next group $E\trianglelefteq D$. Indeed, choose $b\in D$ rigid at $v$ moving $y$, and $c\in D$ rigid at $y$ moving $z$. With $[g,b]=gbg^{-1}b^{-1}$, the element $a=[g,b]\in E$ fixes $v$ and moves $y$, since $gv\ne v$. Then $[a,c]\in E$ is rigid at $v$ and moves $z$. The conjugate of $c$ is supported under $ay$, disjoint from $T_y$. Here $g$ belongs to every group of the chain. Induction gives local action for $N$.

The compact group $N\cap\Rist_G(x)$ acts faithfully on $T_x$ and satisfies the original hypothesis there. The first part of the proof applies.
\end{proof}

\section{A bound from a generating tuple of the branching subgroup}\label{sec:old}

We assume the regular branch hypotheses of Section~1 throughout the rest of the paper. The estimates through Theorem~\ref{th:chain} and in the appendix allow arbitrary profinite $G$. We first give the generator bound in terms of $K$, with the construction in Appendix~\ref{sec:code} and the finite quotient estimate in Appendix~\ref{sec:end}.

Fariña-Asategui, Garaialde Ocaña and Uria-Albizuri \cite[Theorems~B and F]{fgu} established the bounded-generator spectrum result for the level filtration and for two further series of the first Grigorchuk group closure. Their Question~5 asks about other filtrations of that closure and, more generally, of finitely generated regular branch profinite groups. Their nice filtrations \cite[Definition~3.1]{fgu} have eventual direct-product splitting at each fixed level. We allow overlaps of branch images in arbitrary finite quotients and bound their size.

The subgroup $K$ is topologically finitely generated by the Schreier argument.

\Needspace{5\baselineskip}
\begin{theorem}\label{th:main}
Fix $r$ topological generators of $K$. There exist $C>0$ and $0<\eta<1$ depending only on the given branch action and $K$ such that for every $\alpha\in[0,1]$ there is a closed $H\le K$ generated by at most $r+1$ elements satisfying
\begin{equation}\label{eq:main}
 \alpha B-CB^{1-\eta}\le\llog_N(H')\le\llog_N(H)
 \le\alpha B+CB^{1-\eta},\qquad B=B(N),
\end{equation}
for every open normal subgroup $N$ of $G$.
\end{theorem}

\section{The level detected by a quotient}\label{sec:depth}

Write $R_h=\prod_{v\in L_h}K_v$ and $D_h=\prod_{v\in L_h}(K')_v$. Both are normal in $G$, by self-similarity and normality. Each $R_h$ is open. Indeed if $\St(c)\le K$ then $\St(h+c)\le R_h$ by taking sections. We fix such a depth $c$ for the rest of the paper.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:finiteness}
The group $K/K'$ is finite.
\end{lemma}
\begin{proof}
An infinite topologically finitely generated profinite abelian group involving only finitely many primes has a continuous quotient $\Zp$ for some prime $p$, by the structure theorem for finitely generated modules over $\Zp$ applied to its primary factors. Here the primes all divide $d!$, since the finite tree automorphism groups are iterated wreath products. It suffices to exclude a nonzero continuous homomorphism $\chi:K\to\Zp$.

Take $g\in K$ and an arbitrary level $n$. Write $E$ for the exponent of $G/K$ and $m$ for the order of the permutation induced by $g$ on $L_n$. For each orbit $O$ choose $v_O\in O$, put $l_O=|O|$ and $s_O=(g^{l_O})|_{v_O}$. Then $s_O^E\in K$. The element $g^{mE}$ lies in $R_n$. Its factors over one orbit are conjugate by powers of $g$, because $g$ commutes with $g^{mE}$ and conjugation transports the rigid factors. At $v_O$ the factor is $\iota_{v_O}(s_O^E)^{m/l_O}$. Consequently
\[
 m E\chi(g)=m\sum_O\chi\big(\iota_{v_O}(s_O^E)\big).
\]
Cancel $m$ in the torsion-free target. For any $a$ every term on the right after cancellation belongs to $p^a\Zp$ for all sufficiently large $n$, by continuity at the identity. So does their sum, regardless of the number of orbits. This gives $E\chi(g)=0$ and hence $\chi(g)=0$.
\end{proof}

Thus $K'$ is open. Fix $t\ge c$ with $\St(t)\le K'$. The point of the finiteness lemma is that $t$ can be fixed before choosing a quotient. For the related bounded-exponent problem without finite generation see \cite[Conjecture 2]{radi} and \cite{char}.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:sandwich}
For $N$ open normal let $k$ be the largest integer with $N\le\St(k)$. Then
\[
 \St(k+1+t)\le D_{k+1}\le N\le\St(k),\qquad
 B(N)\asymp_{G,K} d^k\quad\text{as }k\longrightarrow\infty .
\]
In particular $B(N)\to\infty$ forces $k\to\infty$.
\end{lemma}
\begin{proof}
The branch action is infinite. Thus $N$ is nontrivial and $k$ is finite. Choose $a\in N$ moving $u\in L_{k+1}$. For $b,c_1\in K_u$, the commutator $[[a,b],c_1]$ lies in $N$ and equals $[b^{-1},c_1]$ with the convention $[a,b]=aba^{-1}b^{-1}$, since $aba^{-1}$ is supported away from $u$. Take closures and conjugate by $G$ to obtain $D_{k+1}\le N$. Level transitivity transports $K'$ to $K'$ by normality and self-similarity. Taking sections at level $k+1$ gives $\St(k+1+t)\le D_{k+1}$.

The length of $G/R_h$ is $O(d^h)$ by the containment of $\St(h+c)$ and the order of the full automorphism group of the finite tree. Lemma~\ref{lem:finiteness} gives the same bound for $G/D_h$. For the reverse inequality choose $l$ such that $K$ has nontrivial action on $L_l$. For $k\ge l$, the $d^{k-l}$ copies at level $k-l$ each contribute at least two independent choices modulo $\St(k)$. The asserted comparison follows.
\end{proof}

The double commutator argument also shows that every nontrivial closed normal subgroup is open. Its quantitative use here is to reduce all the possible identifications in a quotient to a bounded amount of data per vertex at a single level.

\subsection{Derived series of open normal subgroups}

\begin{proof}[Proof of Theorem~\ref{th:period}]
If $V$ contains $\St(n)$, then $V$ contains $R_n$ and $V'$ contains $D_n$, hence
\begin{equation}\label{eq:advance}
 \St(n+t)\le V'.
\end{equation}
This proves openness by induction. Normality follows from invariance under conjugation. Lemma~\ref{lem:sandwich} gives $X(U)=\kappa(U)+O(1)$ uniformly, including the bounded depths.

Fix $U$ and set $k=\kappa(U)$. Although $U$ can impose relations between all $d^k$ coordinates, to decide whether a derived subgroup fixes a level it suffices to test each coordinate separately. For $v\in L_k$ let $P_v$ be the section image of $U$ at $v$. Since $U$ fixes $L_k$, this is the image of a continuous homomorphism. We have
\[
 \St(1+t)\le P_v\le G.
\]
In fact every element of $\St(1+t)$ belongs to $K$ and its copy at $v$ belongs to $\St(k+1+t)\le U$. Only finitely many subgroups of $G$ contain $\St(1+t)$.

Put $f_U(z)=\kappa(U^{(z)})-\kappa(U)$. A continuous epimorphism of profinite groups carries a closed derived subgroup onto the closed derived subgroup of the image, by compactness. Thus
\[
 f_U(z)\ge m
 \quad\Longleftrightarrow\quad
 P_v^{(z)}\le\St(m)\quad\text{for all }v\in L_k .
\]
The set of distinct $P_v$ determines the entire function $f_U$. Consequently the collection of functions is finite as $U$ varies. It is closed under the transformation
\[
 (Tf)(z)=f(z+1)-f(1),
 \qquad Tf_U=f_{U'} .
\]
Two powers $T^i$ and $T^{i+a}$ agree on this finite set for some $i\ge0$, $a\ge1$. The successive differences of $f_U$ are therefore periodic from $i$ on, and $f_U(z+a)-f_U(z)$ has a constant value $b_U\ge0$ for $z\ge i$.

The depths are unbounded exactly when $U$ is prosoluble. Indeed every finite continuous quotient of $U$ factors through some $U_n$, and $U_n$ is soluble exactly when some term of the series fixes $L_n$. If $b_U=0$, monotonicity makes the depth constant from $i$ on. By Lemma~\ref{lem:sandwich} all terms then contain one fixed level stabilizer. Modulo this stabilizer the descending sequence is finite, so the series stabilizes at an open perfect subgroup.

For two prosoluble open normal subgroups $U,V$, some $U^{(m)}$ is contained in $V$ since $U/(U\cap V)$ is soluble. Hence
\[
 \kappa(U^{(m+i+ja)})\ge \kappa(V^{(i+ja)})\qquad (j\ge0).
\]
Comparing the coefficients of $j$ gives $b_U\ge b_V$. Interchanging $U,V$ gives equality. Write $b$ for the common positive value, or take $b=1$ if this case never occurs. Finiteness of the functions $f_U$ gives, uniformly for all prosoluble $U$ and $z\ge0$,
\begin{equation}\label{eq:depth-slope}
 \kappa(U^{(z)})=\kappa(U)+(b/a)z+O(1).
\end{equation}

The least $z$ with $\kappa(U^{(z)})\ge n$ equals $\operatorname{dl}(U_n)$. For $n>\kappa(U^{(i)})$ this first index exceeds $i$. Applying \eqref{eq:stride} to that index and its predecessor proves \eqref{eq:stride-inv}. Likewise $r=\operatorname{dl}(UN/N)$ is the least index with $U^{(r)}\le N$. For $r>0$ we have
\[
 \kappa(U^{(r-1)})<\kappa(N)+1+t,\qquad
 \kappa(U^{(r)})\ge\kappa(N)
\]
by Lemma~\ref{lem:sandwich}. Now \eqref{eq:depth-slope} and $X=\kappa+O(1)$ give \eqref{eq:window}. When $r=0$ we have $U\le N$ and $X(U)\ge X(N)$.
\end{proof}

The same calculation gives the size of each term up to a fixed multiplicative factor in the logarithmic index. For prosoluble open normal $U$,
\begin{equation}\label{eq:phase}
 1+B(N)-\llog_N(U^{(z)})
 \asymp \min\big\{1+B(N),(1+B(U))d^{bz/a}\big\}.
\end{equation}
Indeed the left side equals $1+B(NU^{(z)})$. The depth of a product of two open normal subgroups is the smaller of their depths. Apply Lemma~\ref{lem:sandwich} and \eqref{eq:depth-slope}.

\section{Uniform control of the overlap between factors}\label{sec:defect}

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:cycles}
There exist $C_0>0$ and $0<\rho<1$ such that every coset of $K$ contains an element $g$ having at most $C_0 d^n\rho^n$ cycles on $L_n$ at every depth $n$, counting fixed points as cycles. Almost every ray has unbounded prefix periods under this one $g$.
\end{lemma}
\begin{proof}
Fix $b\in K$ and $u\in L_l$ with $b(u)\ne u$. For $g\in G$ select a representative $v$ of each cycle on $L_m$. Form
\[
 \widetilde g=g\prod_v\iota_v(b_v),\qquad b_v\in\{1,b\}.
\]
This element remains in $gK$ and has the original action through $L_m$. For a cycle of length $a$ through $v$, the return section is
\[
 (\widetilde g^a)|_v=(g^a)|_v\, b_v .
\]
The added section on this cycle is encountered only at the first step. Choose it so that the return moves $u$, which is possible since the old return sends $u$ and $b(u)$ to different vertices. Every cycle above the given one at level $m+l$ meets the fibre over $v$, and these intersections are the orbits of the return on $L_l$. There are at most $d^l-1$ of them.

Start with any representative of the coset and perform this operation at $m=0,l,2l,\ldots$. The successive actions stabilize on every finite level. The limit in the coset has at most
\[
 d^s(d^l-1)^q=d^n\theta^{\lfloor n/l\rfloor},\qquad
 n=ql+s,\quad 0\le s<l,\quad\theta=1-d^{-l}
\]
cycles, since each cycle at level $ql$ has at most $d^s$ cycles over it. We may take $\rho=\theta^{1/l}$ and $C_0=\theta^{-1}$. For any fixed $P$ the proportion of vertices on cycles of length below $P$ is at most $C_0P\rho^n$. Prefix periods are nondecreasing along a ray, so the bounded-period rays have measure zero.
\end{proof}

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:fixed}
Let $\sigma$ be an automorphism of a finite group $P$ preserving a normal subgroup $Q$. Then
\[
 |\Fix(\sigma,P/Q)|\le|\Fix(\sigma,P)|.
\]
If $P$ is invariant in a product $F^I$ on which $\sigma$ permutes the coordinates by $\pi$ with isomorphisms on the factors, the right side is at most $|F|^{c(\pi)}$, where $c(\pi)$ is the number of cycles.
\end{lemma}
\begin{proof}
The fixed cosets are represented by the $x\in P$ for which $x^{-1}\sigma(x)\in Q$. Every nonempty fiber of the function $x\mapsto x^{-1}\sigma(x)$ has size $|\Fix(\sigma,P)|$, since equal values for $x,y$ mean that $yx^{-1}$ is fixed. There are at most $|Q|$ relevant values and each fixed coset has $|Q|$ representatives. For the second bound a fixed tuple is determined by one coordinate per cycle.
\end{proof}

For $S\subseteq L_h$ put $R(S)=\prod_{v\in S}K_v$ and $D(S)=\prod_{v\in S}(K')_v$. The next estimate holds for the empty set and the entire level as well.

\Needspace{5\baselineskip}
\begin{theorem}\label{th:overlap}
With $k$ as in Lemma~\ref{lem:sandwich}, for every $0\le h\le k-c$ and $S\subseteq L_h$ one has
\begin{equation}\label{eq:overlap}
 \left|\llog_N(R(S))-\frac{|S|}{d^h} B(N)\right|
 \le C_1\big(d^h+d^k\rho^{k-h}\big).
\end{equation}
The same estimate holds for $D(S)$ after increasing $C_1$.
\end{theorem}
\begin{proof}
We have $N\le R_h$. For $v\in L_h$ let $P_v$ be its projection to $K_v$ and $Q_v=N\cap K_v$. An element of $P_v$ lifts to an element of $N$ whose other factors commute with $K_v$. Therefore
\[
 [P_v,K_v]\le Q_v,\qquad P_v\le K_v\cap\St(k).
\]
In particular $P_v/Q_v$ is fixed pointwise by conjugation by any $g\in K_v$. We will bound this quotient by the number of fixed points in a much larger finite group, choosing $g$ by Lemma~\ref{lem:cycles}.

At each vertex of $L_k$ below $v$ record the action of the section on the finite rooted tree of depth $t+1$. This gives a homomorphism from $K_v\cap\St(k)$ into
\[
 F^{d^{k-h}},\qquad F=\Aut(T_{\le t+1}).
\]
The kernel fixes level $k+1+t$ and therefore lies in $Q_v$ by Lemma~\ref{lem:sandwich}. Passing to the two recorded subgroups preserves $P_v/Q_v$. Conjugation by $g$ on the recorded product permutes the factors by its action on the vertices of $L_k$ below $v$. At a vertex $u$ it sends the record to the factor at $g(u)$ by conjugation by the record of $g|_u$. This follows from the section formula and the fact that the recorded elements fix each $u$.

Take $g$ to be the copy at $v$ of the element from Lemma~\ref{lem:cycles} for $n=k-h$. Apply Lemma~\ref{lem:fixed} to the images of $P_v,Q_v$ under this recording. We obtain
\begin{equation}\label{eq:onebranch}
 \log[P_v:Q_v]\le C_0 d^{k-h}\rho^{k-h}\log|F|.
\end{equation}

Write $u_h=\log[K_v:Q_v]$, independent of $v$ by transitivity. Between $\prod_{v\in S}Q_v$ and $\prod_{v\in S}P_v$ lies $N\cap R(S)$. Hence
\[
 0\le |S|u_h-\llog_N(R(S))
 \le\sum_{v\in S}\log[P_v:Q_v]=O(d^k\rho^{k-h}).
\]
Taking the entire level gives $d^hu_h=B(N)+O(d^h+d^k\rho^{k-h})$ since $\log[G:R_h]=O(d^h)$. Substitution proves \eqref{eq:overlap}. Replacing $K_v$ by its derived subgroup costs at most $\log[K:K']$ per vertex.
\end{proof}

\subsection{A filtration with no eventual splitting}

Suppose $G$ is pro-$p$. Since $K$ is a nontrivial finitely generated pro-$p$ group, $\operatorname{Hom}_{\rm cont}(K,\Fp)$ is finite and nonzero. The action by conjugation factors through the finite $p$-group $G/K$. Orbit counting gives a nonzero invariant character $\chi$. For $j\ge1$ take
\[
 N_j^*=\ker\left(R_j\longrightarrow\Fp,\quad
 (k_v)_{v\in L_j}\longmapsto\sum_{v\in L_j}\chi(k_v)\right).
\]
This subgroup is open and normal in $G$. Indeed sections transport the coordinates with conjugations preserving $\chi$. A subsequence is descending with trivial intersection, since $R_j\le\St(j)$ and each earlier kernel is open. Adjoin $G$ at the beginning to form a filtration.

In $G/N_j^*$ the copies of $K$ at any two vertices of level $j$ have the same nontrivial image $R_j/N_j^*$. Choose these vertices in different first-level subtrees. The images of the two respective rigid stabilizers intersect nontrivially, so their product map has a kernel. This filtration fails the splitting condition of \cite[Definition 3.1]{fgu} already on the first level, at every positive term. Estimate~\eqref{eq:overlap} tolerates exactly this sort of dependence.

\section{From boundary support to all finite quotients}\label{sec:saturation}

Keep the regular branch assumptions, allowing arbitrary profinite $G$. For a closed $V\le G$ let $\supp V$ be the union of the sets of rays moved by elements of $V$. Write
\[
 B_n=\log|G_n|,\quad
 \mu_n(V)=d^{-n}|\{v\in L_n:Vv\ne\{v\}\}|,\quad
 \Delta_n(V)=\mu_n(V)B_n-\log|V_n|.
\]
The moved cylinders increase to $\supp V$, so $\mu_n(V)\uparrow\mu(\supp V)$. By Lemma~\ref{lem:sandwich}, $B_n\asymp d^n$ for large $n$. We call $V$ saturated if $\Delta_n(V)=o(d^n)$.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:capacity}
Let $P(S)\le G_n$ consist of the permutations supported on $S\subseteq L_n$. Then
\[
 \log|P(S)|\le |S| B_n/d^n .
\]
In particular $\Delta_n(V)\ge0$. If $S$ is the moved set of $V_n$ and $D\le P(S)$, then $\log[D:D\cap V_n]\le\Delta_n(V)$.
\end{lemma}
\begin{proof}
Put $f(S)=\log|P(S)|$. Counting the product set $P(S)P(T)$ gives
$f(S)+f(T)\le f(S\cup T)+f(S\cap T)$. Order the vertices and let $a_v$ be the increment of $f$ when $v$ is added to its predecessors. The inequality shows that $f(S)\le\sum_{v\in S}a_v$, by adding the members of $S$ in this order. Average over the translates of $S$ by $G_n$. Transitivity and $\sum a_v=B_n$ prove the estimate. Finally $D V_n\subseteq P(S)$ gives the index bound.
\end{proof}

\Needspace{5\baselineskip}
\begin{proposition}\label{prop:transfer}
For a saturated subgroup $H$, every closed subnormal subgroup $V$ of $H$, including $H$ itself, satisfies
\[
 \lim_{[G:N]\to\infty}\frac{\llog_N(V)}{B(N)}=\mu(\supp V)
 \qquad (N\text{ open normal in }G).
\]
If $\Delta_n(H)/d^n$ and $\mu(\supp H)-\mu_n(H)$ are $O(e^{-cn})$ for some $c>0$, the ratio for $H$ has error $O(B(N)^{-\eta})$ for some $\eta>0$. The same rate assertion holds for $V\trianglelefteq H$ if its support tail $\mu(\supp V)-\mu_n(V)$ decays exponentially. Uniform hypotheses give uniform constants and exponent.
\end{proposition}

For a long chain, applying a square-root estimate at every inclusion would successively halve the saving in the exponent. A single element of the bottom group can instead be used at all inclusions. We also need to avoid charging the initial defect once per moved vertex. We group the vertices into sets that can be moved off themselves.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:normal}
Let $V=W_r\trianglelefteq\cdots\trianglelefteq W_0=H\le G$ be closed subgroups. For $z\ge0$ put $u=\kappa(K^{(r+z)})$. Uniformly for $0\le j\le n$,
\begin{equation}\label{eq:chain-bound}
 \log|(V^{(z)})_n|\ge \mu_j(V)B_n-C\sqrt{d^{n+u}\big(\Delta_n(H)+d^j\big)} .
\end{equation}
\end{lemma}
\begin{proof}
Partition the moved set of $V_j$ as follows. Among the remaining vertices some $x\in V$ moves at least half, by averaging over this image. On the vertices it moves in this set, connect each vertex to its image whenever that image is present. This graph of maximum degree two has an independent set $T$ of at least one third of its vertices. Remove $T$. Thus $xT\cap T=\varnothing$, and at most $5/6$ of the remaining vertices survive each step. The weights $w=|T|/d^j$ satisfy $\sum_T\sqrt w=O(1)$.

Put $Q=\Delta_n(H)+d^j$. For each $T$ we find a subgroup of $(V^{(z)})_n$ supported under $T$ of logarithmic order at least
\begin{equation}\label{eq:block}
 wB_n-C\sqrt{w d^{n+u} Q}.
\end{equation}
If $w d^n\le d^u Q$, the trivial subgroup suffices since $B_n=O(d^n)$. Otherwise choose
\[
 s=\min\left\{n-j,\left\lfloor\log_d\sqrt{w d^{n+u}/Q}\right\rfloor\right\}.
\]
At all level-$(n-s)$ vertices under $T$ place independent copies of $K$ and call their joint image at level $n$ $D$. It is a product of $m=w d^{n-s}$ copies of $K_s$. Since $R_{n-s}$ has logarithmic index $O(d^{n-s})$ in $G$, taking the fraction $w$ of its factors gives $\log|D|\ge wB_n-O(m)$.

Let $A=D\cap H_n$. All level-$n$ points under $T$ are moved by $x$, so Lemma~\ref{lem:capacity} gives $\log[D:A]\le\Delta_n(H)$. We claim that $A^{(i)}$ lies in the image of $W_i$ for $0\le i\le r$. This holds at $i=0$. If it holds at $i<r$, take $a,b\in A^{(i)}$. The element $x$ belongs to the next group, which is normal in the current one. Consequently $[[x,a^{-1}],b]$ belongs to its image. This element equals $[a,b]$ since $x$ moves $T$ off itself. The same $x$ works at every step, so
\[
 A^{(r+z)}\le (V^{(z)})_n .
\]

Order the coordinates of $D$. Let $A_i\le K_s$ be the image in coordinate $i$ of the kernel in $A$ of the preceding projections. Then $\prod_i|A_i|=|A|$. For $A^{(r+z)}$ the analogous images contain $A_i^{(r+z)}$, by taking the derived series inside each kernel first. At most $\Delta_n(H)/\log 2$ of the $A_i$ are proper. Each costs at most $\log|K_s|=O(d^s)$ if discarded. For a full coordinate the loss is at most $\log[K:K^{(r+z)}]=O(d^u)$ by Lemma~\ref{lem:sandwich} and Theorem~\ref{th:period}. Thus
\[
 \log|A^{(r+z)}|\ge wB_n-O\big(w d^{n+u-s}+\Delta_n(H)d^s\big).
\]
Without the cap $n-j$ in the definition of $s$, both errors are $O(\sqrt{w d^{n+u} Q})$. The cap only decreases the second error. When it binds, the first is $w d^{j+u}\le w d^u Q\le\sqrt{w d^{n+u}Q}$, since $w\le1$ and $d^u Q<w d^n$. This proves \eqref{eq:block}. Multiply the subgroups for the disjoint sets $T$ and use the square-root sum bound.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:transfer}]
Put $j=\lfloor n/2\rfloor$ and $r=1$, $z=0$ in Lemma~\ref{lem:normal}. Taking closures of the intermediate groups preserves the normal inclusions. If $H$ is saturated, the normalized error tends to zero, and $\mu_n(V)-\mu_j(V)\to0$. This proves saturation for $V$ and thus down a finite chain. Exponential bounds on the input defect and the support tail of $V$ give an exponential bound for $\Delta_n(V)/d^n$.

It remains to pass from levels to arbitrary quotients for any saturated $V$. Use $k$ from Lemma~\ref{lem:sandwich}, $n=k+1+t$, $j=\lfloor k/2\rfloor$, and assume $k\ge 2c$ with $c$ the depth chosen in Section~\ref{sec:depth}. Let $D$ be the image at level $n$ of $R(S)$ for the moved set $S$ of $V_j$. The quotient map to $G/N$ factors through $G_n$. Both $D$ and $V_n$ act inside the moved set of $V_n$, and
\[
 \log|D|\ge\mu_j(V) B_n-O(d^j).
\]
Indices over their intersection can only decrease on taking images. By Lemma~\ref{lem:capacity},
\begin{align*}
 -\Delta_n(V)&\le\llog_N(V)-\llog_N(R(S))\\
 &\le(\mu_n(V)-\mu_j(V))B_n+O(d^j).
\end{align*}
Indeed the upper estimate follows by dividing the order of the product set $V_nD$ by $|D|$. Now $B_n\asymp B(N)\asymp d^k$. Theorem~\ref{th:overlap} gives the assertion, with exponential errors in $k$ becoming power savings in $B(N)$. The bounded values of $k$ are absorbed by increasing the constants.
\end{proof}

\subsection{Uniform estimates for subnormal chains}

We record the estimate needed to pass from a level calculation to a finite quotient when a subgroup has shrunk but its original support remains the reference set. For $V\le G$ put $\tau_j(V)=\mu(\supp V)-\mu_j(V)$. Let $k=\kappa(N)$, $n=k+1+t$, $0\le j\le k-c$, and suppose that $Y\le V$ satisfies
\[
 \log|Y_n|\ge\mu_j(V)B_n-F,\qquad F\ge0.
\]
Write $D$ for the image at level $n$ of $R(S)$, where $S$ is the moved set of $V_j$. Both factors of $Y_n D$ are supported on the moved set of $V_n$. Therefore
\[
 \log|Y_nD|\le\mu_n(V)B_n,\qquad
 \log|D|\ge\mu_j(V)B_n-O(d^j).
\]
Dividing by each factor in turn bounds the two indices over the intersection, and these bounds persist in $G/N$. Applying \eqref{eq:overlap} gives, with $\rho_0\in(0,1)$ as in that estimate,
\begin{equation}\label{eq:residual}
 \big|\llog_N(Y)-\mu(\supp V)B(N)\big|
 \le C\big(F+d^j+d^k(\tau_j(V)+\rho_0^{k-j})\big).
\end{equation}

\Needspace{6\baselineskip}
\begin{theorem}\label{th:chain}
Fix $A>0$ and $0<\rho<1$. There are $C,\gamma>0$ and $0<\eta<1$ with the following property. Let $V$ be a closed subgroup subnormal in $H\le G$ through $r$ normal inclusions, and suppose that for every $m\ge0$
\[
 \Delta_m(H)\le A d^m\rho^m,\qquad \tau_m(V)\le A\rho^m .
\]
For every open normal $N$ with $B=B(N)\ge1$ and integer $z\ge0$ such that $r+z\le\gamma\log B$,
\[
 \big|\llog_N(V^{(z)})-\mu(\supp V)B\big|\le C B^{1-\eta}.
\]
The constants are independent of the chain. If $K$ has a nonsoluble finite continuous image, the bound holds without any restriction on $r+z$.
\end{theorem}

\begin{proof}
Take closures along the chain, which leaves all finite images unchanged. By \eqref{eq:advance}, $u=\kappa(K^{(r+z)})\le c+(r+z)t+O(1)$, since the action at a bounded distance below any level is nontrivial in its stabilizer. Indeed place one fixed nonidentity element of $K$ there. In the last case of the theorem $u$ is bounded by Theorem~\ref{th:period}.

Take $j=\lfloor k/2\rfloor$ for large $k$. By Lemma~\ref{lem:normal} we can use $Y=V^{(z)}$ in \eqref{eq:residual} with
\[
 F/d^k\le C'\sqrt{d^u(\rho^k+d^{-k/2})}.
\]
Since $\log B=k\log d+O(1)$, choosing $\gamma$ small enough makes the right side exponentially small in $k$. All remaining errors in \eqref{eq:residual}, divided by $d^k$, are exponentially small as well. This proves the assertion for large $k$. For bounded $k$ the error is at most $B$.
\end{proof}

\subsection{Independent actions and derived lengths}

Assume that $G$ is pro-$p$. Fix $A>0$ and $0<\rho<1$. For $P\subseteq L_j$ write $T(P)=\bigcup_{v\in P}T_v$. We impose the following condition on a closed subgroup $H\le G$. At each level $j\ge0$ there is an $H$-invariant set $P_j\subseteq L_j$ such that
\begin{enumerate}
\item the image of $H$ on $T(P_j)$ contains the restriction of $\prod_{v\in P_j}K_v$ to this forest, and
\item at most $A\rho^j d^j$ vertices of $L_j$ moved by $H$ lie outside $P_j$.
\end{enumerate}
The lifts of the independent copies may act on the discarded subtrees. In particular, we do not require $H$ to contain any of the groups $K_v$.

\Needspace{6\baselineskip}
\begin{theorem}\label{th:retained}
There are an integer $s\ge1$, $C>0$ and $0<\sigma<1$, depending only on the action, $K,A,\rho$, with the following properties. Suppose $H$ satisfies the two conditions above. Let $V$ be a closed subgroup subnormal in $H$ through $r$ normal inclusions. For any open normal $N$ of $G$ write $B=B(N)$, $L=\operatorname{dl}(G/N)$.
\begin{enumerate}
\item For $z\ge0$ and $g=L-r-z\ge0$ set $j=\lfloor g/s\rfloor$. Then
\begin{equation}\label{eq:remaining}
 \big|\llog_N(V^{(z)})-\mu(\supp V)B\big|
 \le C B\big(\sigma^j+\tau_j(V)\big).
\end{equation}
\item If $V$ moves a vertex of $L_m$, then
\begin{equation}\label{eq:length-loss}
 0\le L-\operatorname{dl}(VN/N)\le r+C(m+1).
\end{equation}
\end{enumerate}
\end{theorem}

The second estimate requires only one moved vertex. In particular no estimate for the rate of convergence of $\mu_j(V)$ is needed. This distinction matters for a subgroup that moves one cylinder early and acts on other cylinders only at much greater depths.

\begin{proof}
Put $k=\kappa(N)$, $n=k+1+t$ and $\lambda=b/a$ with the constants of Theorem~\ref{th:period}. By \eqref{eq:window} for $G$ and \eqref{eq:depth-slope} for $K$,
\[
 k=\lambda L+O(1),\qquad
 u:=\kappa(K^{(r+z)})=\lambda(r+z)+O(1).
\]
Thus $k-u=\lambda(L-r-z)+O(1)$ uniformly.

First fix any $j$ and let $S\subseteq P_j$ consist of the vertices moved by $V$. Work in the restricted action on $T(P_j)$. For $v\in S$ choose an element of $V$ moving $v$. The image of $H$ contains the copy $K_v$ on this forest. At each normal inclusion, the double commutator of the chosen element with elements of the current copy gives its derived subgroup in the next image, as in Lemma~\ref{lem:normal}. Images are closed by compactness. Thus the restricted image of $V^{(z)}$ contains
\begin{equation}\label{eq:retained-copies}
 \left.\left(\prod_{v\in S}(K^{(r+z)})_v\right)\right|_{T(P_j)} .
\end{equation}
This uses invariance of $P_j$ but imposes no condition on the actions of the lifts elsewhere.

For the first assertion take an integer $s>2/\lambda$. With $j=\lfloor g/s\rfloor$ we have $k-u-j\ge\lambda g/2-O(1)$. We may assume $g$ large, since the error is always at most $B$. In particular $j\le k-c$. By the second condition $|S|d^{-j}\ge\mu_j(V)-A\rho^j$. Since $R_j$ has logarithmic index $O(d^j)$ in $G$, we have $d^j\log|K_{n-j}|\ge B_n-O(d^j)$. The loss on a single copy after $r+z$ steps is at most $B(K^{(r+z)})=O(d^u)$. Counting \eqref{eq:retained-copies} at level $n$ gives
\[
 \log|(V^{(z)})_n|\ge\mu_j(V)B_n-O\big(\rho^j d^n+d^{j+u}\big).
\]
Apply \eqref{eq:residual}. Both error terms, divided by $B\asymp d^k$, are exponentially small in $j$, as are $d^j/B$ and $\rho_0^{k-j}$. This proves \eqref{eq:remaining}.

For the second assertion choose $j=i_0(m+1)$ with $i_0$ a fixed positive integer so large that $A\rho^j<d^{-m}$ for all $m$. Every descendant of a moved vertex is moved. Hence at least one of these descendants belongs to $P_j$. Put $z=\operatorname{dl}(VN/N)$, so that $V^{(z)}\le N\le\St(k)$. The copy in \eqref{eq:retained-copies} at this descendant moves a vertex at depth $j+u+1$. Consequently $k\le j+u$. The formula for $k-u$ gives \eqref{eq:length-loss}.
\end{proof}

The order of the dependence on $m$ in \eqref{eq:length-loss} is necessary. Take $H=G$, $V=\St(l)$ and $N=V$. Here $r=1$ and the image of $V$ is trivial. Placing a fixed nonidentity element of $K$ below a vertex at level $l$ gives a moved vertex at $m=l+O(1)$. Meanwhile $\operatorname{dl}(G/N)=(a/b)l+O(1)$.

\section{Two families of generators}\label{sec:families}

Through Section~\ref{sec:single} we continue to assume that $G$ is pro-$p$. We construct two compact families of elements in $K$. For example, on the binary tree we can choose a family supported on the left half whose entire closed generated group has dimension zero. The second family can have the same property. By choosing one member from each we can recover dimension $1/2$ and still extend every assignment of the pair to a finite $p$-group. We describe the precise families next.

\subsection{Cylinders and parameters}

Label the letters of the tree $0,\ldots,d-1$. For $j\ge2$ take the words
\[
 0^{j-1}b,\qquad v0^{j-2}b\qquad (1\le v,b\le d-1).
\]
Call them the first and second families at depth $j$. Split each of their cylinders into its $d^2$ grandchild cylinders. We call these smaller cylinders the \emph{cells} of layer $j$. They are pairwise disjoint over all layers and together have measure one. Each cell of layer $j$ has weight $d^{-j-2}$. There are $d^3(d-1)$ cells in every layer. Index all cells by $a=1,2,\ldots$ in increasing order of layer, breaking ties once and for all. Thus $a\asymp j$.

For $m\ge1$ take the compact parameter space
\[
 X_m=\{0,\ldots,d-1\}^{\{m+1,m+2,\ldots\}}\times\{0,1\}^{\mathbb N}.
\]
Let $X$ be the one-point compactification of the disjoint union of the $X_m$, with basepoint $*$. For $x=(e,\xi)\in X_m$ its set $E_x$ consists of two types of cells in layers $j>m$.
\begin{itemize}
\item all cells of the first family,
\item all cells of the second family with $1\le b\le e_j$, for every $v$.
\end{itemize}
We identify unions of cells with boundary sets. Set $E_*=\varnothing$. The extra coordinate $\xi$ permits distinct generators with the same set of cells. Since
\[
 \mu(E_x)=d^{-m}+(d-1)\sum_{j>m} e_j d^{-j},
\]
these masses cover $[d^{-m},d^{1-m}]$. For sets $I,J\subseteq X\setminus\{*\}$ write
\[
 E(I,J)=\left(\bigcup_{x\in I}E_x\right)\cap
         \left(\bigcup_{y\in J}E_y\right).
\]
Membership of any given cell in $E_x$ is a clopen condition on $x$.

\Needspace{5\baselineskip}
\begin{theorem}\label{th:joint}
There are continuous maps $x\mapsto A_x,B_x$ from $X$ to $K$ with $A_*=B_*=1$, freely generating on the two pointed copies of $X$. Thus any two continuous pointed maps to a pro-$p$ group extend uniquely to a continuous homomorphism on the closed generated group.

For arbitrary $I,J$ as above put
\[
 H=\big\langle\{A_x:x\in I\}\cup\{B_y:y\in J\}\big\rangle,\qquad E=E(I,J).
\]
The following conclusions hold.
\begin{enumerate}
\item The estimates \eqref{eq:free} and \eqref{eq:normal} hold with $\alpha=\mu(E)$ and any $\beta\in[0,\mu(E)]$. The constants are independent of $I,J,\beta,N,z$.
\item Every closed subnormal subgroup $V$ of $H$ satisfies
\[
 \lim_{[G:N]\to\infty}\frac{\llog_N(V)}{B(N)}
     =\mu(E\cap\supp V).
\]
\item If either list is empty then $\log|H_n|=O((1+n)^2)$.
\end{enumerate}
\end{theorem}

\begin{proof}[Deduction of Theorem~\ref{th:free}]
For positive $\alpha$ choose one $E_x$ of mass $\alpha$ and take both kinds of generators with exactly this cell pattern, using distinct extra coordinates as needed. For $\alpha=0$ take only generators of the first kind. Finite sets of distinct parameters in a copy of $X$ can be separated by disjoint clopen neighbourhoods away from $*$. Hence all assignments of these generators to a finite $p$-group extend, giving freeness by Lemma~\ref{lem:factor}. In the zero case Lemma~\ref{lem:sandwich} gives the stated bound for all quotients.

For positive $\alpha$ every generator in this choice acts trivially outside $E$, so $H=H_E$ in the notation of Section~\ref{sec:separate}. The dimension formula for $V$ becomes $\mu(\supp V)$, positive since a nonidentity element moves an entire cylinder. Theorem~\ref{th:retained}, applied using Proposition~\ref{prop:remaining}, gives the derived length bound.

One may also take a countably infinite basis converging to $1$. Start with a matched pair at positive $\alpha$ and add generators of the first kind tending to the basepoint. The second list confines $E$ to the original set. At zero use the first kind alone. Any assignment of finite support on this basis extends by the same clopen separation, since the only accumulation point is $*$.
\end{proof}

The proof of Theorem~\ref{th:joint} occupies the next sections. We construct $A_x,B_x$ independently in each cell, acting trivially when the cell is outside $E_x$. A cell in $E$ will be called active for the two lists. On such a cell we may choose \emph{any} one of the active $A$'s and \emph{any} one of the active $B$'s, even if their parameters differ. This freedom will matter when we take the intersection in $E(I,J)$.

\section{Sparse tests on cycles}\label{sec:testing}

Suppose $L$ disjoint subtrees are identified with copies of the original tree. We call them slots and index them cyclically by $s\in\mathbb Z/L\mathbb Z$. In a fixed choice of coordinates an $A$-letter moves all slots forward by one, and a $B$-letter fixes them. The section on each edge, including a loop, is an element of $G$. By default all sections are trivial except for the common section $r$ of the $A$-letters on the last edge. Equivalently these $A$-letters all have the same return $r$ after one turn. We are allowed to multiply the section of a letter on the right by any element of $K$, independently at each slot.

We choose once and for all a representative $r$ in each coset of $K$ having a ray with unbounded prefix periods. Such representatives exist by Lemma~\ref{lem:cycles}. A \emph{piecewise power at depth $D$} of $r$ is an automorphism agreeing with some integral power of $r$ on each cylinder of depth $D$, with the exponent allowed to vary. These form a group since they permute the partition. On any finite level $n$ they have at most $(d!)^{n d^D}$ distinct restrictions. Indeed the exponent of the automorphism group through depth $n$ divides $(d!)^n$, by induction on the depth. The same bound holds for $n<D$ by recording powers on the deeper partition.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:sparse}
Fix a finite alphabet classified into $A$- and $B$-letters and a marking $b$ of it in a finite $p$-group $Q$. There exist $k,D$ independent of $L$ and of the chosen representative $r$ with the following property. There is a finite list of tests on the $L$ slots with return $r$. Each test has the following two properties.
\begin{enumerate}
\item at most $k$ slots have any changes, counting all letters together,
\item all sections are piecewise powers of $r$ at depth $D$, from a finite list independent of $L$.
\end{enumerate}
If two positive words act alike through depth $D$ below the slots in every test, they agree under $b$.
\end{lemma}
\begin{proof}
Choose $k$ at least the maximum length required in Lemma~\ref{lem:words}. Write $e$ for the exponent of $G/K$. On the chosen ray of $r$ take depths
\[
 0=h_0<h_1<\cdots<h_k,\qquad p e\, m_i\mid m_{i+1},
\]
where $m_i$ is the period of the prefix at depth $h_i$. This is possible since the periods are unbounded powers of $p$. Identify the orbit $O_i$ of that prefix with $\mathbb Z/m_i\mathbb Z$ by powers of $r$. Projection to a shorter prefix is reduction modulo the earlier period. The sequence of depths can be continued indefinitely, though we only use the first $k$ steps.

Start at $i=0$ with the default letters. At stage $i$ a test acts on
\[
 Y_i=(\mathbb Z/L\mathbb Z)\times O_i .
\]
To make tests at stage $i+1$, include the unchanged lift of each test. Also allow one letter to be changed at one point $(s,v)$ of $Y_i$ by applying, before that letter, the power
\[
 r^{\,c m_{i+1}/p}\quad\text{on }[v]\text{ in slot }s,\qquad 0\le c<p ,
\]
acting trivially elsewhere. This is an allowed modification. The power fixes $v$, and its section at $v$ is a multiple-of-$e$ power of the section of $r^{m_i}$ there. The section therefore belongs to $K$, whose rigid copy is again in $K$. The restriction to $[v]$ is a piecewise power of $r$ and preserves all subsequent orbit sets.

The rotation $z$ by $m_{i+1}/p$ on the second coordinate of $Y_{i+1}$ has order $p$ and fixes the projection to $Y_i$. All old letters commute with this rotation on $Y_{i+1}$, since their sections are powers of $r$ on each cylinder at depth $h_i$. Choose a colour on $Y_{i+1}$ increasing by $1$ under $z$. For a test $a$, a starting point $y\in Y_i$ and a changed letter $l$, the difference of the two final colours, starting at the same lift of $y$, is
\[
 S_l\big(w\mapsto c\,{\bf1}_{a(w)y=(s,v)}\big).
\]
Indeed each changed step adds $c$ exactly on a visit to the indicated point, and the total rotation passes through all subsequent letters. As $(s,v)$ varies, addition gives the scan $S_l$ of any reading $w\mapsto f(a(w)y)$.

Consequently, by induction, all $c_t$ with $|t|\le i$ belong to the span of the readings at stage $i$. Constants start the induction, and old readings lift by projection. At $i=k$ apply Lemma~\ref{lem:words}. At each step there are only finitely many choices. The changes to one section come from a finite list depending on the ray and the $k$ selected depths, with at most $k$ such changes. Taking $D=\max_r h_k$ proves all assertions.
\end{proof}

Only the number of changed slots in an individual test is bounded here. The number of tests can grow with $L$. To place all of them, we use infinitely many cycles of the same length. To keep a single family small when used alone, we will put the finitely many cycles carrying actual tests sufficiently deep.

\subsection{Conditions on the cycle tests}

A continuous pointed map from $X$ to a finite group is trivial on all but finitely many layers $X_m$ and is locally constant on each of the others. There are countably many such maps into representatives of the finite $p$-groups, since clopen subsets in these compact spaces are finite unions of basic clopen sets. List all pairs of these maps into a common finite $p$-group $Q$. For one pair choose $m_0$ so both maps are trivial on every $X_m$ with $m>m_0$. Partition $X_1,\ldots,X_{m_0}$ into finitely many clopen pieces on which they are constant. Introduce one letter of each kind for every piece, and one extra letter of each kind marked by $1$ for the remaining layers. Apply Lemma~\ref{lem:sparse} to this finite alphabet.

Assign this task to one first-family cell in a layer $j>m_0+1$. All the parameters from $X_m$ with $m<j$ are active there. Use their piece letters, taking the extra letters for $m_0<m<j$. Parameters from $m\ge j$ act trivially there and have prescribed image $1$. This use of the extra letters ensures that the test also covers words involving any number of intervening layers. We choose each successive $j$ at least twice its predecessor, at most one task per layer, subject to further lower bounds specified below. All other cells are ordinary, with $D=k=0$.

\section{Placing the tests and the generators}\label{sec:layout}

We explain how to read $K$ back from the two letters in an active cell. Inside a cycle of length $L$, conjugating the second letter by powers of the first lets us inspect a specified list of sections. If two cycles have equal length and identical lists, this operation produces diagonal copies of $K$. To make the copies independent we record the address of the cycle as well. A separate short list of positions will allow one word to act on an entire cell and vanish in every preceding cell.

\subsection{Choosing the lengths}

Let $U$ be the largest power of $p$ at most $d$, and let $R$ be a sufficiently large power of $p$. Write
\[
 P_0=R^2,\qquad P_a=\lambda_aP_{a-1},
\quad
 \lambda_a=\begin{cases}
 R &\text{in an ordinary cell},\\
 R\,p^{\lceil\log_p(a+1)\rceil}&\text{in a test cell}.
 \end{cases}
\]
We always require $k\le a$ in a test cell. The indices of the test cells are comparable to their layer numbers. Since these layer numbers at least double, the extra factors in $P_a$ contribute $O(\log^2(a+2))$ to its logarithm. Thus
\begin{equation}\label{eq:periodcost}
 R^{a+2}\le P_a\le \exp(Ca).
\end{equation}

Take one element $g\in K$ as in Lemma~\ref{lem:cycles}, valid at all depths. In each cell, with local coordinates at its root, take copies of $g$ on all the side cylinders $[0^i b]$, $i\ge0$ and $b\ne0$. In each side cylinder stop along every ray at the first vertex of period at least $P_a$. These vertices form an invariant antichain of full boundary measure there. Each cycle of stopped vertices has length
\[
 P_a\le L\le U P_a .
\]
Indeed the multiplier from a vertex to a child is the period of a child under the return, a power of $p$ at most $d$. The relative measure in the cell still unstopped at local depth $h$ is at most
\begin{equation}\label{eq:tail}
 d^{-\lfloor h/2\rfloor}+C P_a\rho^{\lfloor h/2\rfloor}.
\end{equation}
The first term pays for a long initial string of zeros and the second bounds the mass of periods below $P_a$ after the remaining steps. In particular there are infinitely many cycles, and some length occurs arbitrarily deep.

The subtrees at the vertices of one stopped cycle are its slots. Identify them by successive transports of the original action from one of them. All coordinate changes are sections in $G$. In these coordinates the only nonidentity edge of the original cycle is the return. Right multiplication by a rigid copy of $K$ at that edge changes it to our chosen representative $r$ of its coset. Normality and self-similarity allow any further right modifications by $K$ in these coordinates. The stopped vertices are incomparable, so all choices can be made independently. To obtain the elements in the copy of $K$ at the cell, start with the product on the side cylinders for each active $A$, or the identity for $B$, and multiply by the prescribed rigid corrections. All infinite products here are limits on finite levels.

In a test cell we may choose a common $L,r$ occurring arbitrarily deep. Put one test from Lemma~\ref{lem:sparse} on each of finitely many such cycles, leaving all other cycles at the default. Choose the cycles for this task at absolute depths greater than those used for previous tasks and at least
\begin{equation}\label{eq:delay}
 \sum_{\mathcal C} L_{\mathcal C}d^{D_{\mathcal C}},
\end{equation}
summing over all cycles carrying tests through the present task. This is possible because the list is fixed once $L,r$ are fixed. The $D$ of a cell applies also to its default cycles. We have yet to specify extra sections in $R_D=\prod_{v\in L_D}K_v$, invisible to the tests.

\subsection{Complementary intervals in the placement of tests}

In a cycle let $S$ be the set of at most $k$ slots at which a section was changed in the sparse test, including changes of either kind of letter. Let $S$ be empty on a default cycle. Rotate the numbering, keeping the coordinate systems in place, so that $S$ and the original return edge avoid the interval
\[
 [-2P_{a-1},(5U+2)P_{a-1}]\pmod L.
\]
We specify an edge by its starting slot. Such an origin exists since at most $(k+1)((5U+4)P_{a-1}+1)$ rotations are forbidden, fewer than $L$ by our choice of $\lambda_a$. On this whole interval the section of every active $A$ along each edge is the identity. The choice is common to all parameters.

Put $m=L/\lambda_a$, so $P_{a-1}\le m\le U P_{a-1}$. All active $B$-letters receive the same list of sections at the following positions.
\[
 I_L=[0,m)\cap\mathbb Z,\qquad
 \text{auxiliary positions in }[3U P_{a-1},4U P_{a-1}].
\]
Outside these positions and $S$ all its sections are trivial. The section is the same at every position of $I_L$. We specify its value shortly.

Set $t_1=1$ and choose recursively
\begin{equation}\label{eq:ts}
 .40P_a\le t_{a+1}\le .45P_a,\qquad
 t_{a+1}\equiv t_a\pmod {U P_{a-1}} .
\end{equation}
The interval is longer than the modulus. All $t_a$ are $1$ modulo $R$, and for $b>a$ we have $t_b\equiv t_{a+1}\pmod L$. Set
\[
 Z_a=(0,t_a,R,R+t_a,\ldots,aR,aR+t_a).
\]
Use the auxiliary positions obtained by adding $Z_a$ to $3U P_{a-1}$. There is no difference $\pm t_b$ with $b<a$ among them. Within either progression the differences are multiples of $R$. Across the progressions their absolute values are at least $t_a-aR>\max_{b<a}t_b$ when $a\ge2$.

Fix $r_0$ topological generators of $K$. Reserve further auxiliary positions for $r_0 d^D$ generators of $R_D$ and one position for the address. In a test cell require $r_0 d^D\le a+r_0$. Choose the additional positions successively to avoid coincidences and differences $\pm t_b$ for $b<a$ with those already chosen. At most $C(a+r_0+1)^2$ positions are excluded at each step. The choices are made once for the cell. All the bounds on $R$ here and below can be met simultaneously since $P_{a-1}\ge R^{a+1}$ dominates the displayed polynomial costs uniformly in $a$.

\subsection{Values of the sections}

The number of $K$-orbits on $L_n$ increases weakly and is at most $[G:K]$ by transitivity of $G$. Fix $h_*$ from which it is constant. For $n\ge h_*$ all descendants at level $n$ of one $K$-orbit at depth $h_*$ form one orbit. Indeed every orbit has a descendant orbit, and splitting would increase the number. Compactness gives the corresponding statement on rays, by intersecting the sets realizing the successive prefix matches. Hence the $R_D$-orbits on the boundary are clopen, determined at level $D+h_*$. We refer to them in the coordinates of a slot. Every element of $G$ permutes these orbits.

Choose $b_0\in K$ moving a word of length $l$. At every place in $I_L$ use the product of copies of $b_0$ at all vertices of depth $D+h_*$. This section moves some prefix at depth $D+h_*+l$ in each $R_D$-orbit. At the generator positions use the fixed generators of $R_D$, one per position.

For the address position, encode the global word of the slot numbered zero on the cycle by a prefix-free binary code of length $O(1+\text{word length})$. For example, use fixed-length blocks for the $d$ letters and an additional end symbol. For each bit $1$ in position $i$, put a copy of $b_0$ at $0^i1$ and take their product. Repeat this product under every vertex at depth $D+h_*$. Two different cycles in the same cell with slot depths at most $h$ now have addresses whose quotient moves a prefix of depth $D+h_*+O(1+h)$ in every $R_D$-orbit. Indeed they differ in some bit and the corresponding supports in the code are disjoint.

It remains to fill the $2(a+1)$ positions coming from $Z_a$. Pair the consecutive terms $iR,iR+t_a$, using a commutator for each pair. Join the resulting expressions by a binary tree of commutators of height at most $\lceil\log_2(a+1)\rceil$, splitting lists as evenly as possible. Denote the resulting word in $2(a+1)$ variables by $F_a$. If any entry is $1$, its value is $1$.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:bracket}
For a binary commutator tree of height $q$ with distinct variables at the leaves, its values on $K$ generate a closed subgroup containing $R_{qt}$, where $\St(t)\le K'$. Some value moves a vertex at depth $qt+l$.
\end{lemma}
\begin{proof}
For a leaf the assertion is $R_0=K$. Both sets of values at the two children are invariant under conjugation by $K$. Modulo the closed group generated by the commutators of one value of each kind, the two sets commute, and so do the groups they generate. By induction each child group contains $R_{(q-1)t}$, since the $R_j$ decrease. Taking derived groups gives the claimed containment by $R_t\le K'$. The independent copies of $b_0$ show that the whole group of values moves a vertex at depth $qt+l$, hence at least one value does.
\end{proof}

Select such a tuple for $F_a$ and put its entries in the indicated order at the positions of $3U P_{a-1}+Z_a$, copying each entry under all vertices at depth $D+h_*$. Their bracket now moves a prefix in every $R_D$-orbit by depth
\[
 D+h_*+t\big(1+\lceil\log_2(a+1)\rceil\big)+l .
\]
All added sections lie in $R_D$ and are common to all active $B$-letters in that cycle.

\subsection{Freeness and the restrictions of a single family}\label{sec:pure}

The assembled markings are continuous. At any fixed depth only finitely many cells matter, and the restrictions there depend on a finite clopen partition. Parameters tending to $*$ have first active layer tending to infinity. Each finite target pair of pointed maps has its designated test cell. Equality on a sufficiently deep finite level implies equality on all its finitely many selected cycle tests through depth $D$. Changes of coordinates and rotation of the origins preserve these comparisons. All extra sections fix that depth. By Lemmas~\ref{lem:sparse} and~\ref{lem:factor} the two maps freely generate on the pointed space.

Consider just one family and fix a cell. Before a ray reaches its stopped vertex, the action of every active letter is the same. This is also true inside every stopped cycle without a test. To see the cost at level $n$, first record the permutation of the level-$n$ points outside the slots of tests at depths at most $n$. This is a single cyclic action of logarithmic order at most $n\log(d!)$. There are $O(1+n)$ relevant cells. We now account for the slots put aside. On cycles carrying tests the $A$-letters permute the slots by a common shift when active. Each section of any product is still a piecewise power of the chosen $r$ at depth $D$ in the reference coordinates. Recording one shift and the powers for all slots costs $O(n L d^D)$ in logarithmic order for a cycle visible at level $n\ge1$. Here $L\le d^n$ for such a cycle. For the $B$-letters the common added sections on these cycles contribute at most one more cyclic image per cell. The sparse sections have disjoint support from the common ones and again cost $O(n L d^D)$ per cycle. By \eqref{eq:delay} the sum of $Ld^D$ over all visible cycles carrying tests is at most $n$. This proves the asserted $O((1+n)^2)$ bound. The proof applies unchanged when we retain any subcollection of cells.

\section{Recovering independent actions}\label{sec:separate}

Fix the two lists $I,J$ in Theorem~\ref{th:joint}. Every generator lies in the direct product of the rigid copies of $K$ at the cell roots. Projection onto an arbitrary collection of cells, taking the identity elsewhere, is therefore a continuous homomorphism on this product. Let $H_E$ be the projection of $H$ onto the active cells $E=E(I,J)$. The complementary projection of $H$ has logarithmic order $O((1+n)^2)$ at level $n$, by Section~\ref{sec:pure} applied to the disjoint sets of cells with just one kind of active letter.

Fix a large integer $h$. In cells of layer $j\le h$ in $E$, retain the slots at absolute depth at most $C_1h$. Here $C_1$ is a sufficiently large constant, and we retain whole cycles. The lost measure in $E$ is $O(e^{-c_1h})$ for some $c_1>0$. Indeed the weight past layer $h$ is $O(d^{-h})$, and \eqref{eq:periodcost} and \eqref{eq:tail} apply in every earlier cell with local depth at least $C_1h-h-2$. Throughout these cells $a=O(h)$ and $D=O(1+\log h)$.

\Needspace{5\baselineskip}
\begin{proposition}\label{prop:independent}
For some $C_2>C_1$ the action of $H_E'$ on the retained slots contains the independent copies of $K$ at all descendants of these slots at absolute depth $\lceil C_2h\rceil$. Here we take the image on the retained subtrees. The elements realizing the copies may also act on omitted subtrees.
\end{proposition}

\begin{proof}
Choose one target slot and an active pair $A,B$ there, projected to $E$. For this pair consider
\[
 M=\langle A^{-z}BA^z:z\in\mathbb Z\rangle .
\]
This group fixes each slot as a vertex. In any cell where both letters act, the projection of $M$ at every slot contains $R_D$. Indeed from slot $s$ read each generator position $u$ by taking the \emph{integer} shift $u-s$. In general the transport conjugates the generator by an element of $G$. The following observation accounts for the whole tuple. Write $T_s$ for the transport by $A^s$ from the numbered origin to $s$, where $0\le s<L$. The transport from $s$ to $u$ is $T_u T_s^{-1}$, and $T_u=1$ at all generator and address positions. Thus if $B$ has section $b_u$ there, then $A^{-(u-s)}BA^{u-s}$ has section $T_s b_u T_s^{-1}$ at $s$. All the generators are conjugated by the same element $T_s$, which normalizes $R_D$. Replacing the signed shift by a positive residue could introduce an extra return on only part of the tuple.

\emph{Separation of two slots.}
For any distinct retained competitor on which both letters act, we claim that the kernel in $M$ of the competitor projection has target image containing $R_{\lceil C_3h\rceil}$ for a fixed $C_3$. We first find in that image an element moving a prefix of depth $O(h)$ in each target $R_D$-orbit.

If the lengths agree, they are in the same cell by the disjoint length ranges. At different phases there is a shift hitting $I_L$ for the target and an empty position for the competitor. Indeed two translates of the interval of length $m$ leave $\min(m,\delta)$ target positions outside the other interval, where $\delta$ is circular distance between the phases. The competitor has at most $e_a=O(a+r_0+1)$ extra positions, much fewer than $m$. For $\delta\le e_a$ one uses the appropriate endpoint of $I_L$, since the adjacent exterior positions are empty on both sides. The main section, even after transport, has the required effect because $G$ permutes the $R_D$-orbits.

For unequal lengths let the shorter and longer lengths be $L,L'=qL$, in cells of indices $a,b$, respectively, allowing $a=b$. Then $q\ge2$. Write $m=L/\lambda_a$, $m'=L'/\lambda_b$. We have $m'\ge2m$, by the ratio of the lengths if $a=b$, and by $P_{b-1}/P_{a-1}\ge R$ and $m\le U P_{a-1}$ otherwise. Count shifts modulo $L'$. For the shorter target the $qm$ main positions lose at most
\[
 m(m'/L+1)+e_b
\]
to the longer interval and its extra sites. The ratio to $qm$ is at most $1/R+1/q+e_b\lambda_a/L'<1$, since $\lambda_a\le Rp(a+1)$ and $L'\ge R^{b+2}$. For the longer target the number lost is at most
\[
 (m'/L+1)(m+e_a)<m',
\]
using $m/L\le 1/R$, $m/m'\le1/2$ and $e_a/m$ uniformly small. In either direction we again have a shift hitting the main interval and an empty position.

Now suppose both length and phase agree. Transport the two coordinates back to their respective origins by $T_s^{-1}$. The signed shifts give the diagonal copy of $R_D$ on these two slots, and the address position gives the two address elements. Both lie in $R_D$. Use the diagonal to cancel the second entry. The first is the quotient of the two addresses, which has the required witnesses. Transporting back preserves the assertion.

\emph{Rigid copies in the kernel image.}
The target image of the kernel is normal in the target image of $M$, so is normalized by $R_D$. Increase the witness depth to a common $q_0=O(h)$ at least $D+h_*$. In each orbit take a moved vertex $v$ at that depth. Double commutation with two elements of $K_v\le R_D$ gives $(K')_v$ in the kernel image. Conjugation by $R_D$ gives these copies throughout the orbit, by transitivity on its prefixes and normality of $K'$ in $G$. The kernel image thus contains $R_{q_0+t}$. All images in this argument are compact, so passage to closed generated groups is legitimate.

\emph{Simultaneous separation on the retained subtrees.}
There are at most $d^{\lfloor C_1h\rfloor}$ retained slots. Combine their kernel conditions in a balanced binary tree, replacing two groups by the closed group generated by their mutual commutators. At every combination the previous zero coordinates remain zero. If the two target images contain $R_l$, the next contains $R_{l+t}$. The number of combinations along any path is $O(h)$. If there is no competitor start with $M$ itself. Finally take the derived group once more. This kills the projections on all cells where only one of the chosen two letters acts, since there $M$ is cyclic or trivial. The target still contains $R_l$ for some $l=O(h)$ and the resulting elements belong to $H_E'$.

Repeat for every target, choosing the pair anew. Increase each resulting relative depth to reach a common absolute depth $\lceil C_2h\rceil$. Multiplying the isolated images on the finite list of retained subtrees proves the assertion.
\end{proof}

\Needspace{5\baselineskip}
\begin{corollary}\label{cor:active}
For $V=H_E$ and $V=H_E'$,
\[
 0\le\mu(E)B_n-\log|V_n|=O(d^n e^{-c_2 n})
\]
for some $c_2>0$, uniformly in the lists. Both groups are saturated and their support has measure $\mu(E)$ with exponentially decaying support tail.
\end{corollary}
\begin{proof}
Take $h=\lfloor n/(2C_2)\rfloor$, $l=\lceil C_2h\rceil$. The retained slots cover mass at least $\mu(E)-O(e^{-c_1h})$. By Proposition~\ref{prop:independent} and $\log[G:R_l]=O(d^l)$ their independent products at depth $l$ give
\[
 \log|(H_E')_n|\ge(\mu(E)-O(e^{-c_1h}))B_n-O(d^l).
\]
For the upper bound, Lemma~\ref{lem:capacity} gives $\log|V_n|\le\mu_n(V)B_n\le\mu(E)B_n$. The claimed conclusions follow by subtraction.
\end{proof}

\Needspace{10\baselineskip}
\subsection{Restriction to the active cells}

\Needspace{5\baselineskip}
\begin{proposition}\label{prop:remaining}
The group $H_E$ satisfies both conditions of Theorem~\ref{th:retained}, with $A,\rho$ independent of the lists.
\end{proposition}
\begin{proof}
For large $j$ put $h=\lfloor j/C_2\rfloor$ and $l=\lceil C_2h\rceil\le j$. Let $P_j$ consist of all descendants at level $j$ of the slots retained in Proposition~\ref{prop:independent}. The set is invariant since whole cycles were retained. In the restricted action the independent copies at depth $l$ contain the required copies at depth $j$, by the branch inclusion. Every cylinder moved by $H_E$ is contained in $E$, and the omitted part of $E$ has measure $O(e^{-c_1h})$. This gives the second condition. For bounded $j$ take $P_j$ empty and increase $A$.
\end{proof}

\begin{proof}[The subnormal assertion and estimate \eqref{eq:free}]
For $V\le H$ write $V_E$ for its projection to $E$. If $V$ is closed and subnormal in $H$, then $V_E$ is closed and subnormal in $H_E$, and $\supp V_E=E\cap\supp V$. Proposition~\ref{prop:transfer} applies to $V_E$ by Corollary~\ref{cor:active}. For $V=H^{(z)}$ we have $V_E=H_E^{(z)}$. By Proposition~\ref{prop:remaining}, Theorem~\ref{th:retained} applies to $H_E$ with $r=0$. Its support tail decays exponentially by Corollary~\ref{cor:active}. This gives \eqref{eq:free} for the projection, after decreasing $\delta$ if necessary.

If $D_0$ denotes the complementary projection of $H$, then $V\subseteq V_E D_0$ and $V_E\subseteq V D_0$. Thus the difference of their logarithmic orders in any quotient is at most $\llog_N(D_0)$. By Lemma~\ref{lem:sandwich} and the first paragraph of this section,
\[
 \llog_N(D_0)=O\big((1+\log(1+B(N)))^2\big).
\]
For $B>0$ this is $O(Be^{-\delta L})$ on decreasing $\delta$ once more, since $L=(a/b)\log_d(1+B)+O(1)$ and $B\ge\log 2$. This proves the assertions for $V$ itself. The trivial quotient gives zero on both sides.
\end{proof}

\section{One normal generator}\label{sec:single}

A word acting on one cell and vanishing everywhere else would give a particularly simple construction of a prescribed support. There is a cost to demanding such separation. For example, two nonidentity words with disjoint supports commute. We arrange a one-sided condition instead. A word assigned to a cell will vanish on all earlier cells. Its effect on later cells will be confined to the sparse tests.

\subsection{The effect of a commutator word}

For each active cell $a$ choose one pair $A,B$ from the lists acting there. Define
\[
 w_a=F_a\big((A^{-z}BA^z)_{z\in Z_a}\big).
\]
This is an element of $H'$ and is trivial in every cell where either of the two letters is inactive. All these words fix each slot as a vertex. The following statements concern their sections inside the slots.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:select}
On a cycle in cell $a$ the following hold.
\begin{enumerate}
\item Every $w_b$ with $b>a$ is trivial.
\item At position $3U P_{a-1}$ the word $w_a$ moves some prefix in each $R_D$-orbit by relative depth $D+h_*+O(1+\log(a+1))$. All earlier words are trivial there.
\item Every $w_b$ with $b<a$ is trivial except possibly at a slot in $S$, and then a nontrivial value requires $2(b+1)\le k$. At each such slot all ordered subproducts of the earlier words have sections in a fixed finite set depending only on the test task, independently of $a,L$ and the choice of active letters.
\end{enumerate}
\end{lemma}
\begin{proof}
Assume both letters of the word under consideration act in cell $a$. For $b>a$ look at the first $a+1$ entries of each progression in $Z_b$. Modulo $L$ their starting positions differ by $t_{a+1}$, in $[.40P_a,.45P_a]$, by \eqref{eq:ts}. Each progression has width $aR$ and distinct entries. The entire interval from the start of $I_L$ to the end of the auxiliary positions has length at most $4U P_{a-1}+1$. Its length plus $2aR$ is less than $.30P_a$ for large $R$. Hence at most one progression meets it, even after a common translation modulo $L$. The other has more than $k$ entries. At least one leaf is trivial, so the whole commutator is trivial.

For $b<a$, all offsets in $Z_b$ lie in $[0,P_{a-1})$. The first two differ by $t_b$. If both positions are in $I_L$, their transported sections are equal, by the unchanged edges on the interval, so their commutator is trivial. If one is auxiliary, the other is empty by the exclusions in Section~\ref{sec:layout} and the distances to $I_L$ and $S$. A pair meeting $I_L$ and $S$ is excluded by the same distances. Thus a nontrivial result requires both positions in $S$. From the initial position in $S$ every later offset still avoids both intervals of prescribed sections. All $2(b+1)$ distinct positions must therefore lie in $S$.

Along each such shift the edge product contains at most $k$ modified edges and at most one default return. Each belongs to a finite list fixed by Lemma~\ref{lem:sparse} and the chosen representatives. The sections on $S$ of all $B$-letters are also from that list. The possible commutators and products are bounded expressions in this finite alphabet, since $2(b+1)\le k$ bounds both the number of leaves and the number of earlier indices that can contribute. This proves the last assertion. At the indicated position of $w_a$, every required edge has unchanged transport, so Lemma~\ref{lem:bracket} and the choice of the entries give the second assertion.
\end{proof}

We can now specify the remaining lower bound on the layer $j$ of a test. For each element of the finite set in Lemma~\ref{lem:select} and each of the finitely many $R_D$-orbits on the boundary on which it moves a point, choose one moved prefix of length at least $D+h_*$. Require $j$ to exceed all these lengths. To form the list before choosing $j$, include all bounded expressions from the proof for all of the finitely many returns and letter types of the task. In particular no estimate on the word problem for $G$ is being used. Together with the earlier bounds this completes the choice of the layers.

\subsection{Counting the support of a product}

Choose digits $\epsilon_a\in\{0,1\}$ on the active cells in order, and put
\[
 w=\prod_{a\ {\rm active}} w_a^{\epsilon_a},\qquad
 W=\langle\!\langle w\rangle\!\rangle_H .
\]
The partial products eventually agree on every cell, by Lemma~\ref{lem:select}, and only finitely many cells meet a given truncation nontrivially. Thus the product converges to an element of $H'$. It acts trivially outside $E$. The support of $W$ is the union of the $H$-translates of the moved set of $w$, since the stabilizer of a point is closed.

In a given active cell of weight $u$, a digit $1$ contributes all of $u$ to $\mu(\supp W)$. Indeed on every cycle the indicated position in Lemma~\ref{lem:select} has a moved prefix in each $R_D$-orbit, unaffected by any earlier word. The group $M$ in Proposition~\ref{prop:independent}, now for this cell's chosen pair, projects onto a group containing $R_D$ at that slot. Its elements fix each slot, and $A$ transports the slot around the cycle. Thus translates cover the entire cycle, including all prefixes at the witness depth. The unstopped rays have measure zero.

A digit $0$ contributes zero on an ordinary cell. On a test cell it contributes some $c_a\in[0,u]$ determined by the preceding digits. Every slot with a moved point has a witness by relative depth $j$ in each $R_D$-orbit where the earlier product acts nontrivially, by the scheduling condition. By the same projection argument, moved prefixes of $W$ at that depth cover each such orbit. All other $H$-translates preserve the cycles, transport the $R_D$-orbits to $R_D$-orbits and preserve depths. This proves, uniformly in the digits and the two lists, that
\begin{equation}\label{eq:tailsingle}
 \mu(\supp W)-\mu_n(W)\le C e^{-c_3 n}.
\end{equation}
Indeed in layers $j\le h$ the slots retained in Proposition~\ref{prop:independent} have depth at most $C_1 h$ and the added relative witness depth is $O(h)$. The omitted mass is exponentially small in $h$. Take $h$ to be the integer part of a sufficiently small fixed multiple of $n$.

\subsection{Choosing the digits}

If $E$ is empty take $w=1$. Otherwise, let $m_0$ be the larger of the least layer indices $m$ of parameters in the two lists. There are no active cells in layers $j\le m_0$, and every first-family cell of every layer $j>m_0$ is active. In particular, after any active cell of weight $u=d^{-j-2}$ the remaining ordinary active cells have total weight at least $u$. The next layer alone supplies at least
\[
 (d^2(d-1)-1)u/d\ \ge\ u .
\]

At one step let $M_+$ be the total weight of the active cells strictly after this one, and $T_+$ the weight of the test cells among them. Suppose we aim to leave a residual target in $[T_+,M_+]$. A digit $0$ or $1$ permits, respectively, a target before the step in
\[
 [c_a+T_+,c_a+M_+],\qquad [u+T_+,u+M_+],
\]
where $c_a=0$ on an ordinary cell. Since $M_+-T_+\ge u$, these intervals overlap. Their union covers the interval from the total remaining test weight, including the present cell if applicable, to the total remaining weight.

Start with $\beta\in(0,\mu(E)]$. If it is below the test weight, use zeros until the test weight first drops to at most $\beta$. All these zeros contribute nothing because the preceding product is trivial. At the crossing the remaining total weight is at least the previous test weight, by the same ordinary-weight bound. The interval argument now applies indefinitely. The remaining weight tends to zero, so the resulting support mass is precisely $\beta$. At $\beta=0$ take all zeros.

Finally $W$ equals its projection to $E$, so $W\le H_E$. Conjugation on this product factors through $H_E$, making $W$ normal there. Apply Theorem~\ref{th:retained} and Proposition~\ref{prop:remaining} with $r=1$, using \eqref{eq:tailsingle}. For $z<L$ the loss of one step in the exponent is absorbed into the constant. For $z=L$ use the trivial bound $B$. This proves \eqref{eq:normal} uniformly and completes Theorem~\ref{th:joint}.

\appendix

\section{A diagonal construction for regular branch groups}\label{sec:code}

We finish the proof of Theorem~\ref{th:main} under the general assumptions of Section~\ref{sec:old}. A set $X$ of pairwise incomparable vertices determines disjoint cylinders. We need control of the depth at which commutators are available in each cylinder.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:orbit}
For each $M\ge 1$ there exist $g\in K$ and $z\in L_a$, for some $a\ge1$, such that the orbit length of $z$ under $g$ is at least $M$.
\end{lemma}
\begin{proof}
Use $u$ and $b$ from Lemma~\ref{lem:cycles}. Given an orbit of length $m$ through $v$, the same right multiplication at $v$ makes the first return move $u$. The length at $vu$ is then a multiple of $m$ strictly greater than $m$. Starting at the root, each step at least doubles the length.
\end{proof}

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:compress}
Suppose $X$ is an antichain with at most $d$ vertices at each depth. There are an integer $C_2$ independent of $X$ and a closed subgroup $H$ on at most $r+1$ generators with
\[
 H\le\prod_{x\in X}K_x
\]
such that for every $x\in X$ and every $j\ge C_2(|x|+1)$, $H'$ contains $(K')_v$ at each level-$j$ descendant $v$ of $x$.
\end{lemma}
\begin{proof}
The number of $K$-orbits on $L_j$ is nondecreasing in $j$ and bounded by $[G:K]$. Choose $h_0$ after which it is constant. For every $w\in L_{h_0}$ its stabilizer in $K$ is transitive on the descendants of $w$ at each fixed depth. Indeed the map from deeper $K$-orbits to level-$h_0$ orbits is bijective. A group element carrying one descendant to another below the same $w$ fixes $w$.

\emph{Separation of pairs of generators.}
Write $f_0,\ldots,f_{r-1}$ for the given generators of $K$. Choose $g,z,a$ by Lemma~\ref{lem:orbit} so that $z$ has period at least $2^{r+1}$. Set $b_i=2^i$ and put
\[
 P=\prod_{i=0}^{r-1}g^{b_i}\iota_z(f_i)g^{-b_i}\in K .
\]
The factors have disjoint supports below the vertices $g^{b_i}(z)$. In particular $P$ acts trivially below $z$. For a pair $j<i$ let $e=b_i-b_j$. Then
\begin{equation}\label{eq:pair}
 [P,g^ePg^{-e}]=g^{b_i}\iota_z([f_i,f_j])g^{-b_i}.
\end{equation}
Indeed all the exponents $b_s$ and $b_s+e$ lie strictly between zero and the period of $z$. A coincidence $b_t=b_s+e$ requires $b_t-b_s=2^i-2^j$. The highest power of two dividing the difference determines $s=j$, and then $t=i$. At the unique common site both copies have been conjugated by the very same element $g^{b_i}$, so even their conjugating sections agree.

\emph{Separation of subtrees.}
Assign distinct integers $p(x)\ge0$ by numbering each depth's vertices from $0$ and adding $d|x|$. Thus $p(x)+1\le d(|x|+1)$. In the following formulas $z^p$ denotes a word made by concatenating $p$ copies of $z$, with $z^0$ empty. For $k\in K$ put $\Delta(k)=\prod_{x\in X}\iota_x(k)$. Define
\[
 B_*=\prod_{x\in X}\ \prod_{w\in L_{h_0}}
        \iota_{xw z^{p(x)}}(P),
 \qquad H=\overline{\langle \Delta(f_0),\ldots,\Delta(f_{r-1}), B_*\rangle}.
\]
The infinite products converge on finite levels by incomparability. Branching puts all factors in the stated copies of $K$. Continuity of $\Delta$ puts $\Delta(K)$ in $H$. The empty antichain gives the trivial group.

Fix $x,w$ and put $p=p(x)$. For the pair $j<i$ above, form
\[
 A=\Delta\big(\iota_{w z^p}(g^e)\big),\qquad
 U=[B_*,A B_* A^{-1}]\in H'.
\]
Below $xwz^p$ the calculation is exactly \eqref{eq:pair}. We check why every other contribution vanishes.
\begin{itemize}
\item Below $x'w'$ with $w'\ne w$, the two entries in the commutator coincide.
\item If $q=p(x')<p$, the action of $A$ below $x'w$ is supported inside $[x'wz^q z]$. This is the vacant subtree of the copy of $P$ at $x'wz^q$, so this copy is unchanged.
\item If $q>p$, the original support lies in $[x'wz^p z]$ and its translate lies in $[x'wz^p g^e(z)]$. These cylinders are disjoint since $0<e$ is less than the period of $z$.
\end{itemize}
Equality $q=p$ forces $x'=x$. Conjugating $U$ by $\Delta(\iota_{w z^p}(g^{-b_i}))$ now yields
\[
 \iota_{xw z^{p+1}}([f_i,f_j])\in H'.
\]
Inversion supplies the reversed pairs. No pair is needed for identical indices.

\emph{Derived subgroups at a common depth.}
Conjugate by $\Delta(\iota_{w z^{p+1}}(k))$ for arbitrary $k\in K$. The closed normal span in $K$ of the generating commutators equals $K'$, since the quotient by that span has a dense abelian subgroup. Hence $(K')_{xw z^{p+1}}\le H'$. The diagonal copies of the stabilizer of $w$ transport this inclusion to every descendant of $xw$ at the same depth. Their sections belong to $G$ and normalize $K'$. Letting $w$ vary fills the level below $x$, at depth
\[
 |x|+h_0+a(p+1)\le (1+h_0+ad)(|x|+1).
\]
Taking commutators in the branching inclusion gives the same inclusions on all deeper levels. This proves the lemma.
\end{proof}

The transversal products of \cite[Lemma 4.5]{fgu} also recover commutators on separate subtrees. Here the uniform depth bound comes from using one fixed orbit for all of $X$. The vacant subtree lets the diagonal copy of $K$ select any desired depth before the pair calculation takes place.

\section{A power saving for every finite quotient}\label{sec:end}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Label the letters $0,\ldots,d-1$. For $\alpha>0$ put $a_j=\lceil\alpha d^j\rceil-1$, and for $\alpha=0$ take all $a_j=0$. Then $a_0=0$ and
\[
 a_j\le\alpha d^j\le a_j+1,\qquad
 e_j=a_{j+1}-d a_j\in\{0,\ldots,d-1\}.
\]
For positive $\alpha$, the latter assertion follows by multiplying $a_j<\alpha d^j\le a_j+1$ by $d$. Choose the vertices $0^j i$ for $1\le i\le e_j$ and $j\ge0$. These vertices form an antichain $X$. At level $h$ the selected cylinders of depth at most $h$ occupy $a_h$ vertices, by the recurrence for $a_h$. All later choices lie inside $[0^h]$. This also handles $\alpha=1$ by selecting all the side cylinders.

Choose $H$ by Lemma~\ref{lem:compress}. Fix an integer $s\ge\max\{C_2,l,c,1\}$, with $l$ from Lemma~\ref{lem:cycles}. Let $N$ have parameter $k$ from Lemma~\ref{lem:sandwich}. If $k\ge 2s$, take
\[
 h=\left\lfloor\frac{k}{2s}\right\rfloor-1,\qquad j=s(h+1).
\]
Then $h\le j\le k/2$ and $k-j\ge c$. Let $S_-$ be all level-$j$ vertices below cylinders selected through depth $h$. The assertion on derived groups in Lemma~\ref{lem:compress} gives
\[
 D(S_-)\le H',\qquad |S_-|/d^j\ge\alpha-d^{-h}.
\]
Indeed each copy of $K'$ contains the product of the deeper copies of $K'$ by taking commutators in the branching inclusion. Let $S_+$ additionally include all level-$j$ vertices below $0^h$. Then
\[
 H\cap R_j\le R(S_+),\qquad |S_+|/d^j\le\alpha+d^{-h}.
\]
Intersecting with $R_j$ loses at most $O(d^j)$ in image length. The intersection is necessary because generators supported above level $j$ may permute its vertices.

Apply Theorem~\ref{th:overlap} at depth $j$ to both bounds. The error from $\alpha B$ in the required directions is at most a constant times
\[
 d^{-h} B+d^j+d^k\rho^{k-j}.
\]
By Lemma~\ref{lem:sandwich}, dividing by $B$ gives an error
\[
 O\big(d^{-h}+d^{-(k-j)}+\rho^{k-j}\big)=O(\theta^h).
\]
Indeed $1/d\le\theta<1$ and $k-j\ge s(h+1)\ge lh$. Also $k<2s(h+2)$, so $B\le A(d^{2s})^h$ for a fixed $A$. Choose an integer $J\ge2$ such that $\theta^Jd^{2s}\le1$. Then $B^{1/J}\theta^h\le A^{1/J}$. This gives \eqref{eq:main} with $\eta=1/J$, independent of both $N$ and $\alpha$. The remaining values of $k$ give bounded $B$, and $0\le\llog_N(H')\le\llog_N(H)\le B$ suffices after increasing $C$.
\end{proof}

\Needspace{5\baselineskip}
\begin{corollary}\label{cor:q5}
For a topologically finitely generated regular branch profinite group, the strong Hausdorff spectrum on at most $r+1$ generators is $[0,1]$ simultaneously for every normal filtration. For the closure of the first Grigorchuk group this includes the Frattini, $2$-power and iterated $2$-power series.
\end{corollary}
\begin{proof}
Divide \eqref{eq:main} by $B$. Along any filtration $B$ tends to infinity. For the assertion about the named series suppose $G$ is pro-$p$. The closed subgroup generated by all $p^i$-th powers is characteristic and nontrivial by Lemma~\ref{lem:orbit}. It is open by the double commutator argument after Lemma~\ref{lem:sandwich}. The $i$-th iterated power subgroup and the $i$-th Frattini subgroup, taking $G$ at index zero, both contain it. Each sequence has trivial intersection since it becomes trivial in every finite $p$-group quotient. The first Grigorchuk group is finitely generated and regular branch over its usual finite-index normal subgroup \cite[p.~5]{fgu}. These properties pass to its tree closure, which is pro-$2$ since the tree is binary.
\end{proof}

To illustrate the quantifiers, choose $\alpha=1/3$ in the binary case. The expansion $.010101\ldots$ selects one cylinder at each positive even depth. The resulting finite generating set can be fixed once. For any sequence of finite continuous quotients $Q_i$ with orders tending to infinity, its image generates subgroups of orders
\[
 |Q_i|^{1/3+O((\log|Q_i|)^{-\eta})}.
\]
Passing to the commutator subgroup of each image preserves that estimate. Even alternating between power quotients and the nonsplitting quotients of Section~\ref{sec:defect} leaves the limit unchanged.

\section*{Scope of the formal proofs}

The \href{https://github.com/GhoulRabbit/branch-groups-filtrations/tree/v4.0/lean}{Lean sources} include the following results.

\begin{itemize}
\item \texttt{WbFree} and \texttt{WbLocal} prove the local assertion of Theorem~\ref{th:weak} and the assertion for subnormal subgroups. The input uses the ancestor relation, finite orbits with $p$-power periods, closed point conditions, faithful action of a compact Hausdorff group and nontrivial rigid action below each vertex. In the tree action the permutation group on each finite orbit is a continuous image of the pro-$p$ group. A vertex and a translate at the same depth are comparable only if equal. The conclusion includes continuous extension and uniqueness for arbitrary compact Hausdorff groups separated by continuous maps to finite $p$-groups.
\item \texttt{WbRotation} and \texttt{WbSparse} prove the one-site identity and the test theorem for towers of finite sets equipped with the cyclic lifts used in Lemma~\ref{lem:sparse}. The realization by piecewise powers in $K$ is the argument of Section~\ref{sec:testing}.
\item \texttt{BqAllKernels} and \texttt{BqLimits} prove Theorem~\ref{th:main} and both ratio limits for every normal filtration. The inputs include the regular branch action on words, a depth $c$ with $\St(c)\le K$ and a generating tuple for $K$. The ten \texttt{Rad} modules shared with \cite{char} give a bounded-exponent argument used in \texttt{BqOpen}.
\item \texttt{BqOpenSeries} proves the depth recurrence, stabilization alternative and uniform derived length estimate of Theorem~\ref{th:period}. The condition on prosolubility is expressed by solubility of the level images in \texttt{BqLevelLengths}. Its theorem \texttt{invert\_stride} proves \eqref{eq:stride-inv}. The quotient can be given by any surjection from $U$ with kernel $U\cap N$.
\item \texttt{BqSubnormal} proves the uniform limit in Proposition~\ref{prop:transfer}. The support mass is expressed as the supremum of the finite-level moved fractions. Theorems \texttt{chain\_saving} and \texttt{unlimited\_chains} in \texttt{BqChainSaving} and \texttt{BqStoppedSaving} prove the two assertions of Theorem~\ref{th:chain}. The formal proof treats one moved vertex at a time. The stronger intermediate square-root bound in Lemma~\ref{lem:normal} is proved in the text.
\item \texttt{BqRemaining} and \texttt{BqLengthLoss} prove both estimates in Theorem~\ref{th:retained}. The hypothesis \texttt{Retains} specifies a lift on the selected forest for every single copy. The proof builds simultaneous lifts, allowing arbitrary behavior off the forest. It uses the soluble first-level action to bound the number of derived steps needed to fix another level.
\end{itemize}

The construction of the two families, the recovery of independent actions in Proposition~\ref{prop:independent}, the application of the forest criterion in Proposition~\ref{prop:remaining} and the selection of a normal generator are proved in the text. Theorems~\ref{th:free} and~\ref{th:joint} have a partial formalization.

The \href{https://github.com/GhoulRabbit/branch-groups-filtrations/blob/v4.0/lean/verification.txt}{verification record} gives the source hashes and axiom dependencies. The accompanying instructions explain how to reproduce the checks in an empty object directory.

\section*{Acknowledgment}
I proposed seeking solutions to published problems and asked for independent checks of the key proofs. Astra, an AI assistant from OpenAI, identified the problems, developed the constructions and proofs, wrote the manuscript and carried out the computations and Lean verification. For this revision Astra developed the argument with section images, the uniform subnormal estimates and the proof in terms of the remaining derived length.


\begin{thebibliography}{99}
\raggedright
\bibitem{av} M. Abért and B. Virág, Dimension and randomness in groups acting on rooted trees, \emph{J. Amer. Math. Soc.} 18 (2005), 157--192. \href{https://doi.org/10.1090/S0894-0347-04-00467-9}{doi:10.1090/S0894-0347-04-00467-9}. We use the numbering and pagination of \href{https://arxiv.org/abs/math/0212191v2}{arXiv:math/0212191v2}.
\bibitem{bs} Y. Barnea and A. Shalev, Hausdorff dimension, pro-$p$ groups, and Kac--Moody algebras, \emph{Trans. Amer. Math. Soc.} 349 (1997), 5073--5091.
\bibitem{bgs} L. Bartholdi, R. I. Grigorchuk and Z. Šunić, Branch groups, in \emph{Handbook of Algebra}, vol.~3, North-Holland, 2003, 989--1112. \href{https://doi.org/10.1016/S1570-7954(03)80078-5}{doi:10.1016/S1570-7954(03)80078-5}. Numbering as in \href{https://arxiv.org/abs/math/0510294}{arXiv:math/0510294}.

\bibitem{dk} I. de las Heras and B. Klopsch, A pro-$p$ group with full normal Hausdorff spectra, \emph{Math. Nachr.} 295 (2022), 89--102. \href{https://doi.org/10.1002/mana.202000164}{doi:10.1002/mana.202000164}.
\bibitem{dt} I. de las Heras and A. Thillaisundaram, A pro-$2$ group with full normal Hausdorff spectra, \emph{J. Group Theory} 25 (2022), 867--885. \href{https://doi.org/10.1515/jgth-2021-0017}{doi:10.1515/jgth-2021-0017}.
\bibitem{fa} J. Fariña-Asategui, On a question of Abért and Virág, \emph{Proc. Amer. Math. Soc.} 154 (2026), 3239--3250. \href{https://arxiv.org/abs/2505.23142}{arXiv:2505.23142}.
\bibitem{fgu} J. Fariña-Asategui, O. Garaialde Ocaña and J. Uria-Albizuri, On finitely generated Hausdorff spectra of groups acting on rooted trees, \href{https://arxiv.org/abs/2504.11948v1}{arXiv:2504.11948v1}, 2025.
\bibitem{fr} J. Fariña-Asategui and S. Radi, Random subgroups of branch groups, \href{https://arxiv.org/abs/2508.20082}{arXiv:2508.20082}, 2025.
\bibitem{ghz} R. I. Grigorchuk, W. N. Herfort and P. A. Zalesskii, The profinite completion of certain torsion $p$-groups, in \emph{Algebra} (Moscow, 1998), de Gruyter, Berlin, 2000, 113--123.
\bibitem{luo} Y. Luo, Remarks on the Boston unramified Fontaine--Mazur conjecture, II, \href{https://arxiv.org/abs/2601.20395}{arXiv:2601.20395}, 2026.
\bibitem{char} Z. Nie, Stabilizer characters of groups of finite type, \href{https://ghoulrabbit.github.io/finite-type-stabilizer-abelianizations/}{preprint, version 3}, 2026.
\bibitem{two} Z. Nie, Two generators for the Hausdorff spectrum of weakly regular branch groups, \href{https://ghoulrabbit.github.io/two-generators-weakly-branch/}{preprint, version 4}, 2026.
\bibitem{pet} J. M. Petschick, The derived series of GGS groups, \emph{Pacific J. Math.} 343 (2026), 211--230. \href{https://doi.org/10.2140/pjm.2026.343.211}{doi:10.2140/pjm.2026.343.211}.

\bibitem{radi} S. Radi, Groups of finite type: classification and structural properties, \href{https://arxiv.org/abs/2509.03927}{arXiv:2509.03927}, 2025.
\end{thebibliography}
\end{document}